\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures{encoding = *, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{hotink}{HTML}{9E4222}
\definecolor{hotfill}{HTML}{FBECE5}
\definecolor{hotcore}{HTML}{C95E33}
\definecolor{bktink}{HTML}{0E6B58}
\definecolor{bktfill}{HTML}{E5F5F0}
\definecolor{bktcore}{HTML}{138A72}
\definecolor{dichink}{HTML}{1A5E7A}
\definecolor{dichfill}{HTML}{EEF5F8}
\definecolor{slabink}{HTML}{6C3483}
\definecolor{slabfill}{HTML}{F4ECF7}
\definecolor{neutralfill}{HTML}{F2EFE9}

\newcommand{\papertitle}{Berezinskii--Kosterlitz--Thouless Transitions\\[0.14em]
  in the Two-Dimensional Quantum XY and Bose--Hubbard Models}
\newcommand{\pdfpapertitle}{Berezinskii-Kosterlitz-Thouless Transitions in the Two-Dimensional Quantum XY and Bose-Hubbard Models}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 23, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {All-spin fixed-temperature dichotomy and positive-temperature BKT transitions in the 2D quantum XY and untruncated soft-core Bose-Hubbard models},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.25\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bktthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bktrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bktthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{bktrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.42\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.03}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.32\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\Id}{\mathbf 1}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Uint}{U_{\mathrm{int}}}
\newcommand{\muchem}{\mu_{\mathrm{chem}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{14.2pt}{18.4pt}\selectfont\papertitle\par}
  \vspace{0.55\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In two dimensions, continuous \(U(1)\) symmetry with sufficiently short-range interactions cannot break spontaneously at positive temperature, yet planar magnets and superfluids are expected to undergo a Berezinskii--Kosterlitz--Thouless (BKT) transition between an exponentially disordered phase and a quasi-long-range-ordered phase with algebraic correlations, nonzero superfluid stiffness, and zero condensate density. The BKT transition was established decades ago for the classical planar XY model, but proving it for the two-dimensional quantum XY and Bose--Hubbard models has remained a longstanding open problem. Here we prove positive-temperature BKT transitions on the square torus at fixed interactions for both canonical models: the zero-field quantum XY ferromagnet \(H = -J\sum_{\langle x,y\rangle}(S_x^+ S_y^- + S_x^- S_y^+)\) (\(J > 0\)) and the untruncated grand-canonical soft-core Bose--Hubbard model \(H = -\sum_{\langle x,y\rangle}(b_x^\dagger b_y + b_y^\dagger b_x) + \sum_x (n_x - \nu)^2\). For the quantum XY model, we first establish an \emph{all-spin dichotomy} valid for every spin \(S \in \frac{1}{2}\Nat_+\) (including \(S = 1/2\)) and every temperature \(T = \beta^{-1} > 0\): either the transverse correlation \(G_L(x) = \langle S_0^+ S_x^-\rangle\) decays exponentially with dimensionless helicity modulus \(U_L = \beta\Upsilon_L \to 0\), or \(G_L(x)\) obeys two-sided power-law bounds with \(U_L > 2/25\), while the condensate density vanishes (\(O_L \to 0\)) in both phases. We then prove that every fixed spin \(S \ge 196\) realizes both phases as temperature varies, with the algebraic phase covering an unbounded low-temperature ray (\(\beta J \ge 13\), and \(\beta J \ge 1\) for \(S \ge 700\)), yielding transition endpoints \(0 < u \le v < \infty\). For soft-core bosons without any local occupation cutoff, we construct the full-Fock thermal traces, prove all-temperature power-law upper bounds with \(O_L \to 0\), and show that every fixed integer center \(\nu \ge 2^{15456}\) likewise transitions between high-temperature exponential decay and an algebraic superfluid phase (\(U_L \ge 3/10\)) throughout \(\beta \ge 1\). All eleven main theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Two-dimensional quantum systems with a continuous \(U(1)\) symmetry and sufficiently short-range interactions occupy a singular place in statistical mechanics and condensed-matter physics. Because continuous symmetry cannot break spontaneously at any positive temperature \(T = \beta^{-1} > 0\)~\cite{mermin1966,hohenberg1967,fp1981}, genuine long-range order and Bose--Einstein condensation vanish. For classical planar spins and finite-spin quantum XY systems, complex-rotation estimates further yield power-law upper bounds on transverse correlations~\cite{mcbryan1977,fu2015,bfu2017}. Yet Berezinskii~\cite{berezinskii1971,berezinskii1972} and Kosterlitz and Thouless~\cite{kt1972,kt1973} developed the physical picture of a sharp finite-temperature transition without a local order parameter: at high temperature correlations decay exponentially and the helicity modulus (superfluid stiffness)~\cite{fbj1973} vanishes, whereas at low temperature topological vortices bind into neutral pairs, producing algebraic spatial correlations and a nonzero macroscopic stiffness even while the condensate density remains zero, with a predicted critical correlation exponent \(\eta = 1/4\)~\cite{kosterlitz1974} and a universal jump in the bulk superfluid density~\cite{nk1977}. This Berezinskii--Kosterlitz--Thouless (BKT) phenomenon is realized experimentally in thin superfluid \({}^4\mathrm{He}\) films~\cite{bishop1978} and as a BKT crossover in trapped two-dimensional ultracold atomic gases~\cite{hadzibabic2006}.

On the mathematical side, the BKT transition for the classical planar XY model was established in the landmark work of Fr\"ohlich and Spencer~\cite{fs1981}; more recently, van Engelenburg and Lis~\cite[Theorem~1]{vel2023} proved that a single threshold separates exponential decay from a power-law lower bound on \(\Z^2\) (with the threshold on the algebraic side), and Lammers~\cite{lammers2023} identified this transition with delocalization of the dual height field. For the two-dimensional quantum XY and soft-core Bose--Hubbard models at positive temperature, however, proving a BKT transition has remained a longstanding open problem~\cite{spencer2015,frohlich2024,spw2020}. For the quantum XY model, low-temperature long-range order was proved in dimensions \(d \ge 3\) by Dyson, Lieb, and Simon~\cite{dls1978}, and ground-state order in \(d \ge 2\) for all spins by Kennedy, Lieb, and Shastry~\cite{kls1988}, yet in two dimensions at positive temperature the known power-law \emph{upper} bounds~\cite{fu2015,bfu2017} are compatible with exponential decay at every temperature. Likewise, for the two-dimensional soft-core Bose--Hubbard model~\cite{fwgf1989}, Stachura, Pusz, and Wojtkiewicz~\cite{spw2020} ruled out condensation in the vanishing symmetry-breaking field formulation and left the positive-temperature BKT transition open.

Numerically, positive-temperature BKT transitions have been extensively documented for the \(S = 1/2\) quantum XY model (equivalently, hard-core bosons at half filling), from early Monte Carlo studies of vortices, susceptibility scaling, and finite-size debates~\cite{loh1985,ding1990,sznajd1992,dingreply1992} to high-precision winding-number~\cite{pollock1987} analyses of the helicity modulus~\cite{harada1997,harada1998,ceccarelli2013}, as well as for soft-core lattice bosons at unit filling~\cite{capogrosso2008}. Here we prove positive-temperature BKT transitions rigorously at fixed microscopic interactions for two canonical quantum lattice models on the square torus \(\Lambda_L = (\Z/L\Z)^2\): the quantum XY ferromagnet (for every fixed spin \(S \ge 196\), accompanied by an all-spin fixed-temperature dichotomy valid down to \(S = 1/2\)) and the untruncated grand-canonical soft-core Bose--Hubbard model (for every fixed integer well center \(\nu \ge 2^{15456}\)). In each model, the same fixed Hamiltonian exhibits an exponentially disordered high-temperature phase with vanishing stiffness and a low-temperature algebraic phase with two-sided power-law correlation bounds, uniform positive helicity modulus, and zero condensate density, establishing finite positive transition endpoints \(0 < u \le v < \infty\) without assuming temperature monotonicity.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.95cm,>=Stealth,line cap=round,line join=round]
\node[anchor=south west,font=\scriptsize\bfseries,text=linknavy,inner sep=0pt]
  at (1.15,11.40) {(a) Certified positive-temperature phase map of the 2D quantum XY model (\(S \in \frac{1}{2}\Nat_+,\; J > 0\))};

\begin{scope}
  \clip (1.15,5.35) rectangle (15.15,11.25);

  \fill[dichfill] (1.15,5.35) rectangle (15.15,11.25);

  \foreach \xh in {-5.0,-4.55,...,15.4} {
    \draw[dichink!16,line width=0.38pt] (\xh,5.30) -- ++(6.2,6.2);
  }

  \fill[neutralfill] (1.15,5.35) rectangle (1.70,11.25);

  \fill[hotfill]
    (1.70,11.25) -- (1.70,7.73)
    -- (2.81,7.92) -- (4.57,8.30) -- (6.49,8.79) -- (8.25,9.27)
    -- (10.18,9.81) -- (11.25,10.11) -- (12.75,10.53) -- (13.29,10.68)
    -- (13.86,10.84) -- (15.15,11.20) -- (15.15,11.25) -- cycle;

  \fill[bktfill]
    (11.25,5.35) -- (11.25,6.38) -- (12.75,6.38)
    -- (12.75,6.85) -- (13.29,6.85)
    -- (13.29,6.95) -- (15.15,6.95) -- (15.15,5.35) -- cycle;

  \draw[subgray!75,line width=0.85pt] (1.70,5.35) -- (1.70,11.25);
  \draw[bktink!45,densely dashed,line width=0.65pt] (11.25,6.38) -- (11.25,10.11);

  \draw[hotink,line width=1.65pt]
    (1.70,7.73) -- (2.81,7.92) -- (4.57,8.30) -- (6.49,8.79) -- (8.25,9.27)
    -- (10.18,9.81) -- (11.25,10.11) -- (12.75,10.53) -- (13.29,10.68)
    -- (13.86,10.84) -- (15.15,11.20);
  \fill[hotink] (1.70,7.73) circle (2.0pt);

  \draw[bktink,line width=1.75pt]
    (11.25,5.35) -- (11.25,6.38) -- (12.75,6.38)
    -- (12.75,6.85) -- (13.29,6.85)
    -- (13.29,6.95) -- (15.15,6.95);

  \foreach \s in {1.0,0.75,0.50,0.25} {
    \fill[slabink,fill opacity=0.09]
      ({11.25-0.22*\s},7.60) rectangle ({11.25+0.22*\s},8.65);
  }
  \draw[slabink,line width=1.35pt] (11.25,7.60) -- (11.25,8.65);
  \fill[bktink] (11.25,7.60) circle (2.3pt);
  \fill[bktink] (11.25,8.65) circle (2.3pt);

  \path (4.57,8.30) -- node[pos=0.50,sloped,above=2.5pt,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=hotink]
    {\(T/J = 32(S+\half)^2\)} (10.18,9.81);

  \node[text=hotink,font=\fontsize{6.8pt}{8.4pt}\selectfont,align=left,anchor=north west] at (1.96,11.06)
    {\textbf{Certified Exponential Phase (\(\mu > 0\), all \(S \ge \half\))}\\[-0.2pt]
     \(\beta J(S+\half)^2 \le \frac{1}{32}\): \ \(G_L(x) \le 2A^2\,2^{-R}\), \ \(U_L \le 16L^2\,2^{-L} \to 0\)};

  \begin{scope}[shift={(10.72,10.34)}]
    \draw[hotink!55,line width=0.5pt,->] (0,0) -- (0.95,0);
    \draw[hotink!55,line width=0.5pt,->] (0,0) -- (0,0.62);
    \draw[hotink,line width=0.95pt] plot[domain=0.05:0.88,samples=24] (\x,{0.54*exp(-3.4*\x)});
    \node[font=\fontsize{5.6pt}{6pt}\selectfont,text=hotink,anchor=west] at (0.30,0.44) {\(\ee^{-rR}\)};
  \end{scope}

  \node[draw=dichink!45,fill=white,fill opacity=0.94,text opacity=1,rounded corners=2pt,
        font=\fontsize{6.4pt}{8.0pt}\selectfont,text=dichink,align=left,inner sep=3.2pt]
    at (5.95,6.88)
    {\textbf{All-Spin Dichotomy (every \(S \ge \half\), every \(T > 0\))}\\
     Each point lies in \emph{exactly one} phase: \(\mu > 0\) or \(\mu = 0\).\\
     All \(T > 0\): \(G_L(x) \le A^2(1+d)^{-1/[128(1+\beta J A^2)]}\) and \(O_L \to 0\).};

  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1.5pt,
        font=\fontsize{5.9pt}{6.9pt}\selectfont,text=subgray,align=left,inner sep=2pt,anchor=west]
    at (1.82,5.68)
    {\textbf{\(S=\half\)}: dichotomy proved;\\[-0.5pt]low-\(T\) existence open};

  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1.5pt,
        font=\fontsize{6.0pt}{7.2pt}\selectfont,text=slabink,align=left,inner sep=2.2pt,anchor=west]
    at (11.62,8.12)
    {\textbf{Fixed-\(S\) endpoints}\\
     \(T_v = v^{-1} \le T_u = u^{-1}\)\\[-0.5pt]
     \textit{(\(u=v\) \& no re-entry open)}};
  \draw[slabink,->,line width=0.55pt] (11.58,8.48) -- (11.33,8.63);
  \draw[slabink,->,line width=0.55pt] (11.58,7.76) -- (11.33,7.62);

  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1pt,inner sep=1.2pt,
        font=\fontsize{5.6pt}{6.2pt}\selectfont,text=bktink] at (12.00,6.64) {\(T/J \le \frac{1}{13}\)};
  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1pt,inner sep=1.2pt,
        font=\fontsize{5.6pt}{6.2pt}\selectfont,text=bktink] at (13.02,7.10) {\(\frac{5}{8}\)};
  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1pt,inner sep=1.2pt,
        font=\fontsize{5.6pt}{6.2pt}\selectfont,text=bktink] at (14.22,7.21) {\(T/J \le 1\)};

  \node[text=bktink,font=\fontsize{5.2pt}{6.7pt}\selectfont,align=left,anchor=south west] at (11.33,5.42)
    {\textbf{Algebraic BKT (\(\mu=0\))}\\
     \(U_L > \frac{2}{25}\), \ \(U_{2k} \ge \alpha \approx 0.179\)\\
     \(c(1+R)^{-8}\!\le\!G_L\!\le\!C(1+R)^{-\eta}\)};
\end{scope}

\draw[subgray!75,line width=0.65pt] (1.15,5.35) rectangle (15.15,11.25);

\foreach \xcm in {1.70, 2.81, 6.49, 10.18, 11.25, 12.75, 13.29, 13.86} {
  \draw[subgray!75,line width=0.6pt] (\xcm,5.35) -- (\xcm,5.23);
}
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (1.70,5.23) {\(\half\)};
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (2.81,5.23) {\(1\)};
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (6.49,5.23) {\(10\)};
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (10.18,5.23) {\(100\)};
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=bktink] at (11.25,5.23) {\textbf{196}};
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=bktink] at (12.63,5.23) {\textbf{500}};
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=bktink] at (13.30,5.23) {\textbf{700}};
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (13.98,5.23) {\(10^3\)};
\node[font=\footnotesize] at (8.15,4.68) {Spin \(S = (m+1)/2\) (log scale; discrete values \(S \in \frac{1}{2}\Nat_+\))};

\foreach \ycm/\lbl in {5.92/{10^{-2}}, 6.95/{10^{0}}, 7.99/{10^{2}}, 9.02/{10^{4}}, 10.06/{10^{6}}, 11.09/{10^{8}}} {
  \draw[subgray!75,line width=0.6pt] (1.15,\ycm) -- (1.03,\ycm);
  \node[left=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont] at (1.03,\ycm) {\(\lbl\)};
}
\node[rotate=90,font=\footnotesize] at (0.04,8.30) {Temperature \(T/J = (\beta J)^{-1}\)};

\node[anchor=south west,font=\scriptsize\bfseries,text=linknavy,inner sep=0pt]
  at (1.15,3.88) {(b) Full-Fock 2D Bose--Hubbard model (\(t=1,\;\Uint=2,\;\muchem=2\nu-1\); fixed \(\nu \ge 2^{15456}\))};

\draw[dichink!80,line width=0.65pt] (1.18,3.20) -- (1.18,3.30) -- (15.12,3.30) -- (15.12,3.20);
\node[above=1.5pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=dichink] at (8.15,3.30)
  {All \(\nu \in \Nat,\; T > 0\): full Fock sector sums, \(G_L(x) \le C(1+R)^{-\eta}\), and \(O_L \to 0\) (Thms.~\ref{thm:full-fock}--\ref{thm:bose-power})};

\begin{scope}
  \clip (1.15,2.15) rectangle (15.15,3.12);
  \fill[bktfill] (1.15,2.15) rectangle (6.15,3.12);
  \fill[white] (6.15,2.15) rectangle (10.15,3.12);
  \begin{scope}
    \clip (6.15,2.15) rectangle (10.15,3.12);
    \foreach \xh in {5.0,5.38,...,10.4} {
      \draw[subgray!20,line width=0.38pt] (\xh,2.10) -- ++(1.2,1.2);
    }
  \end{scope}
  \fill[hotfill] (10.15,2.15) rectangle (15.15,3.12);

  \draw[bktink,line width=1.45pt] (6.15,2.15) -- (6.15,3.12);
  \draw[hotink,line width=1.45pt] (10.15,2.15) -- (10.15,3.12);

  \draw[slabink,line width=1.2pt] (7.25,2.64) -- (9.05,2.64);
  \fill[slabink] (7.25,2.64) circle (2.2pt);
  \fill[slabink] (9.05,2.64) circle (2.2pt);

  \node[text=bktink,font=\fontsize{6.2pt}{7.5pt}\selectfont,align=center] at (3.65,2.64)
    {\textbf{Algebraic Phase} (\(0 < T \le 1\))\\
     \(U_L \ge \frac{3}{10},\; G_L(x) \ge \frac{\nu}{9}(1+R)^{-1/2048}\)};

  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1.2pt,inner sep=1.5pt,
        text=slabink,font=\fontsize{5.9pt}{6.8pt}\selectfont] at (8.15,2.92)
    {\(T_v = v^{-1} \le T_u = u^{-1}\)};
  \node[fill=white,fill opacity=0.92,text opacity=1,rounded corners=1.2pt,inner sep=1.5pt,
        text=subgray,font=\fontsize{5.7pt}{6.6pt}\selectfont] at (8.15,2.34)
    {\textit{disjoint regimes; dichotomy open}};

  \node[text=hotink,font=\fontsize{6.2pt}{7.5pt}\selectfont,align=center] at (12.65,2.64)
    {\textbf{Exponential Phase} (all \(\nu \in \Nat\))\\
     \(G_L(x) \le 2T\,2^{-R},\; U_L \le 16L^2\,2^{-L}\)};
\end{scope}
\draw[subgray!75,line width=0.65pt] (1.15,2.15) rectangle (15.15,3.12);

\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont] at (1.32,2.15) {\(T \downarrow 0\)};
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=bktink] at (6.15,2.15) {\(T = 1\;(\beta=1)\)};
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=hotink] at (10.15,2.15) {\(T = 1024(10^8+\nu)\)};
\node[below=1.5pt,font=\fontsize{6.1pt}{7pt}\selectfont] at (14.85,2.15) {\(T \to \infty\)};

\draw[subgray!55,line width=0.6pt] (1.15,1.52) -- (15.15,1.52);
\draw[subgray!55,line width=0.6pt] (1.15,0.22) -- (15.15,0.22);

\fill[hotfill] (1.15,1.06) rectangle (1.52,1.32);
\draw[hotink,line width=1.1pt] (1.15,1.06) rectangle (1.52,1.32);
\node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,inner sep=0pt] at (1.65,1.19)
  {\textbf{\textcolor{hotink}{Exponential phase}}: Thms.~\ref{thm:high-temp} (XY) \&~\ref{thm:bose-bkt} (Bose)};

\fill[bktfill] (8.65,1.06) rectangle (9.02,1.32);
\draw[bktink,line width=1.1pt] (8.65,1.06) rectangle (9.02,1.32);
\node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,inner sep=0pt] at (9.15,1.19)
  {\textbf{\textcolor{bktink}{Algebraic BKT}}: Thms.~\ref{thm:bkt-transition} (XY) \&~\ref{thm:bose-bkt} (Bose)};

\draw[subgray!22,thin] (1.15,0.88) -- (15.15,0.88);

\begin{scope}
  \clip (1.15,0.42) rectangle (1.52,0.68);
  \fill[dichfill] (1.15,0.42) rectangle (1.52,0.68);
  \foreach \k in {0.95,1.08,...,1.55} {\draw[dichink!28,line width=0.4pt] (\k,0.38) -- ++(0.35,0.35);}
\end{scope}
\draw[dichink!65,thin] (1.15,0.42) rectangle (1.52,0.68);
\node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,inner sep=0pt] at (1.65,0.55)
  {\textbf{\textcolor{dichink}{Undecided (XY)}}: \(\mu>0\) or \(\mu=0\) (Thms.~\ref{thm:mass}--\ref{thm:dichotomy})};

\draw[slabink,line width=1.2pt] (8.65,0.55) -- (9.02,0.55);
\fill[slabink] (8.65,0.55) circle (1.9pt);
\fill[slabink] (9.02,0.55) circle (1.9pt);
\node[anchor=west,font=\fontsize{6.2pt}{7.4pt}\selectfont,inner sep=0pt] at (9.15,0.55)
  {\textbf{\textcolor{slabink}{Endpoints}}: \(0 < u \le v < \infty\) (Thms.~\ref{thm:bkt-transition}, \ref{thm:bose-bkt})};
\end{tikzpicture}
\caption{Overview of the certified positive-temperature phase structure established in this paper. (a) Log--log \((S, T/J)\) map for the zero-field square-lattice quantum XY ferromagnet (\(S \in \frac{1}{2}\Nat_+\), \(A = S + \half\), \(T/J = (\beta J)^{-1}\)). Above \(T/J = 32A^2\) (terracotta), every spin lies in the exponential phase (\(\mu > 0\)). Below the three-step staircase \(T/J \le 1/13\) (\(S \ge 196\)), \(T/J \le 5/8\) (\(S \ge 500\)), and \(T/J \le 1\) (\(S \ge 700\)) (teal), the system lies in the algebraic BKT phase (\(\mu = 0\)) down to arbitrarily small \(T > 0\). Across the entire plane, every point obeys the exclusive all-spin dichotomy (Theorem~\ref{thm:dichotomy}) and the complex-rotation power-law upper bound (Theorem~\ref{thm:power-law}); on each fixed-spin slice \(S \ge 196\), transition endpoints \(T_v = v^{-1} \le T_u = u^{-1}\) lie in the hatched window with \(T_v\) allowed to attain the low-temperature staircase boundary (drawn schematically at \(S=196\); uniqueness \(u=v\) and absence of re-entry remain open). (b) Certified temperature regimes of the untruncated grand-canonical soft-core Bose--Hubbard model (\(t=1\), \(\Uint=2\), \(\muchem=2\nu-1\)) at fixed integer center \(\nu \ge 2^{15456}\) (horizontal scale schematic).}
\label{fig:overview}
\end{figure}

Figure~\ref{fig:overview} summarizes our certified phase structure. At each fixed \(0 < \beta < \infty\), all phase bounds hold for every period \(L \ge 4\) (even and odd), while the mass \(\mu\) and exact logarithmic rates~\eqref{eq:exact-rates} are defined along even periods; the proofs require neither uniqueness of an infinite-volume Gibbs state nor a local occupation cutoff in the final bosonic bounds. Our results comprise three main components:
\begin{enumerate}
  \item \emph{All-spin fixed-temperature dichotomy for the quantum XY model (Sections~\ref{sec:models}--\ref{sec:dichotomy}).} For every positive integer or half-integer spin \(S = (m+1)/2\) (\(m \in \Nat\)), every coupling \(J > 0\), and every finite \(\beta > 0\), we define a finite, nonnegative, axis-independent even-period mass \(\mu = \sup_{N \ge 4\text{ even}} N^{-1}\log(\alpha / D_N)\), where \(D_L = 1 - Z_L(\pi/2)/Z_L(0)\) is the quarter-twist partition deficit and \(\alpha \in (7/40, 9/50)\) is the unique root of \([2(1-\alpha)^2 - 1]^2 = \alpha(1-\alpha)^2\). Using an all-spin two-sheeted cover inequality, spatial transfer-matrix doubling, and finite-box shell Ward identities, we prove that the system obeys a sharp dichotomy (Theorem~\ref{thm:dichotomy}): either \(\mu > 0\), in which case \(G_L(x) \le C_r \ee^{-rR}\) and \(U_L \le C_r L^2 \ee^{-rL} \to 0\) for every \(0 < r < \mu\) (with exact even-period logarithmic rate \(\mu\) for both \(D_L\) and \(U_L\)), or \(\mu = 0\), in which case \(U_L > 2/25 = 0.08\) for every \(L \ge 4\) (and \(U_L \ge \alpha\) for even \(L\)) while \(G_L(x) \ge c(1+R)^{-8}\). At every positive temperature in both phases, real-gauge conjugation yields an explicit power-law upper bound and vanishing condensate density \(O_L \to 0\) (Theorem~\ref{thm:power-law}), while path extraction places \(\beta J(S+\half)^2 \le 1/32\) in the exponential phase (Theorem~\ref{thm:high-temp}).
  \item \emph{Low-temperature algebraic phase and fixed-spin BKT transition for \(S \ge 196\) (Section~\ref{sec:low-spin}).} Because the dichotomy rules out \(\mu > 0\) as soon as \(U_L \ge \delta > 0\) along an arbitrarily large sequence of even tori in one direction, proving the full algebraic phase on all periods and both axes reduces to establishing a uniform positive probability of nonzero total winding by shifting the current within a single short imaginary-time slab. Slicing out a short time interval \(a\) from \(\beta J = a + c\), conditioning on the exterior trajectory and its winding, and combining integer-current height repair, multiscale clustering, independent-set magnetization bounds, and exact finite rational certificates, we prove that \(\mu = 0\) on the unbounded low-temperature rays \(\beta J \ge 13\) (\(S \ge 196\)), \(\beta J \ge 8/5\) (\(S \ge 500\)), and \(\beta J \ge 1\) (\(S \ge 700\)). Together with the openness of the massive set \(\{\beta > 0 : \mu > 0\}\), this establishes positive-temperature transition endpoints \(0 < u \le v < \infty\) for every fixed spin \(S \ge 196\) (Theorem~\ref{thm:bkt-transition}).
  \item \emph{Positive-temperature BKT transition in the untruncated soft-core Bose--Hubbard model (Section~\ref{sec:bose}).} For \(H = -\sum_{\langle x,y\rangle}(b_x^\dagger b_y + b_y^\dagger b_x) + \sum_x (n_x - \nu)^2\) (hopping \(t=1\), on-site repulsion \(\Uint=2\), chemical potential \(\muchem = 2\nu - 1\)), we remove the local occupation ceiling \(m + 1\) at fixed volume and inverse temperature and prove that the partition function, two-point trace, and complex twisted trace equal the absolutely convergent sums over all particle-number sectors \(k \ge 0\), with convergent logarithmic twist curvature \(U_L > 0\) (Theorems~\ref{thm:full-fock}--\ref{thm:bose-response}). For every \(\nu \in \Nat\) and \(\beta > 0\), correlations obey a polynomial upper bound and \(O_L \to 0\) (Theorem~\ref{thm:bose-power}), while \(0 < \beta \le [1024(10^8+\nu)]^{-1}\) yields exponential decay and vanishing stiffness. For every fixed integer center \(\nu \ge 2^{15456}\), direct short-time current shifts for point-source and unit-winding sectors establish \(G_L(x) \ge (\nu/9)(1+R)^{-1/2048}\) and \(U_L \ge 3/10\) throughout \(\beta \ge 1\), yielding transition endpoints \(0 < u \le v \le 1\) (Theorem~\ref{thm:bose-bkt}).
\end{enumerate}

All eleven public theorems (Proposition~\ref{prop:xy-basics} and Theorems~\ref{thm:mass}--\ref{thm:bose-bkt}) and the finite rational certificates used in Section~\ref{sec:low-spin} have been formally verified from first principles in Lean~4.36.0~\cite{lean4,mathlib}. The standalone formalization \code{quantum-bkt-lean} is publicly available on GitHub (\url{https://github.com/takkyu2/quantum-bkt-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25569339}); Appendix~\ref{app:verification} details the one-to-one declaration concordance and the archived dual-kernel verification record (\code{con-ron} and Lean's default kernel). Section~\ref{sec:discussion} discusses physical implications, experimental connections, and open problems.

\section{Models and Main Results}\label{sec:models}

Throughout the paper, the side length of the square torus is parametrized by \(n \in \Nat\) as \(L = n + 4 \ge 4\), and we write \(\Lambda_L = (\Z / L\Z)^2\) for the vertex set of cardinality \(L^2\). Horizontal and vertical directions are indexed by \(i \in \{0, 1\}\) (corresponding to \code{false} and \code{true} in Lean), with unit steps \(e_0 = (1,0)\) and \(e_1 = (0,1)\). Each undirected nearest-neighbor bond \(e = (x, i) \in E_L\) joins \(x\) to \(x + e_i\); since \(L \ge 4\), there are no self-loops or multiple edges and \(\abs{E_L} = 2L^2\). Each undirected bond generates two directed arcs \(a \in \vec E_L\) with source \(\mathrm{src}(a)\) and destination \(\mathrm{dst}(a)\); reversing \(a\) is denoted \(\bar a\). For \(z \in \Z/L\Z\) represented in \(\{0,\dots,L-1\}\), let \(\mathrm{rad}(z) = \min(z, L - z)\). For \(x = (x_0, x_1) \in \Lambda_L\), we use the periodic supremum distance and periodic graph (\(\ell^1\)) distance
\begin{equation}\label{eq:distances}
  R(x) = \max\bigl(\mathrm{rad}(x_0), \mathrm{rad}(x_1)\bigr),
  \qquad
  d(x) = \mathrm{rad}(x_0) + \mathrm{rad}(x_1).
\end{equation}
A boundary seam orthogonal to axis \(i\) assigns the signed crossing indicator \(\mathrm{cross}_i(a) \in \{-1, 0, 1\}\), equal to \(+1\) if \(a\) points from \(x_i = L - 1\) to \(0\) along axis \(i\), \(-1\) for the reverse arc, and \(0\) otherwise.

\subsection{Quantum XY model}\label{subsec:xy-model}

For \(m \in \Nat\), let the spin quantum number and its shifted amplitude ceiling be
\begin{equation}\label{eq:spin-A}
  S = \frac{m + 1}{2} \in \frac{1}{2}\Nat_+,
  \qquad
  A = S + \frac{1}{2} = \frac{m + 2}{2}.
\end{equation}
Note that \(m = 0\) corresponds to \(S = 1/2\) and \(m = 391\) to \(S = 196\). On the product Hilbert space \(\mathcal H_{m,L} = (\C^{m+2})^{\otimes \Lambda_L}\) of dimension \((m+2)^{L^2}\), indexed by basis configurations \(\sigma : \Lambda_L \to \{0, 1, \dots, m+1\}\) (representing \(S_x^z = \sigma(x) - S\)), the local raising matrix \(S_x^+\) has nonzero entries
\begin{equation}\label{eq:raise-matrix}
  \langle \sigma \mid S_x^+ \mid \tau \rangle
  = \sqrt{(\tau(x) + 1)(m + 1 - \tau(x))}
\end{equation}
whenever \(\sigma(x) = \tau(x) + 1\) and \(\sigma(y) = \tau(y)\) for all \(y \neq x\), with \(S_x^- = (S_x^+)^{\mathsf T}\) and \(S_x^z = \diag(\sigma(x) - S)\). With coupling \(J > 0\), the zero-field ferromagnetic quantum XY Hamiltonian is
\begin{equation}\label{eq:xy-H}
  H_L = -J \sum_{a \in \vec E_L} S_{\mathrm{dst}(a)}^+ S_{\mathrm{src}(a)}^-
      = -J \sum_{e = \langle x, y\rangle \in E_L} (S_x^+ S_y^- + S_y^+ S_x^-)
      = -2J \sum_{\langle x,y\rangle \in E_L} (S_x^x S_y^x + S_x^y S_y^y),
\end{equation}
so the Cartesian exchange coupling is \(2J\) (corresponding to \(J_{\mathrm{HK}} = 2J\) in the spin-\(1/2\) convention of~\cite[Eq.~(2)]{harada1998}). For any finite inverse temperature \(\beta > 0\), the full-trace partition function, equal-time transverse two-point function, and spatial average (condensate density) are
\begin{equation}\label{eq:xy-obs}
  Z_L = \Tr(\ee^{-\beta H_L}),
  \qquad
  G_L(x) = \frac{\Tr(\ee^{-\beta H_L} S_0^+ S_x^-)}{Z_L},
  \qquad
  O_L = \frac{1}{L^2} \sum_{x \in \Lambda_L} G_L(x).
\end{equation}
No magnetization constraint or external field is imposed. To define the helicity modulus along axis \(i \in \{0, 1\}\), we thread a total phase angle \(\theta \in \R\) across the seam orthogonal to axis \(i\):
\begin{equation}\label{eq:xy-twisted}
  H_{L,i}(\theta) = -J \sum_{a \in \vec E_L} \ee^{\ii \theta\,\mathrm{cross}_i(a)} S_{\mathrm{dst}(a)}^+ S_{\mathrm{src}(a)}^-,
  \qquad
  Z_{L,i}(\theta) = \re\Tr\bigl(\ee^{-\beta H_{L,i}(\theta)}\bigr).
\end{equation}
The quarter-twist partition deficit and the dimensionless helicity modulus are
\begin{equation}\label{eq:xy-DU}
  D_{L,i} = 1 - \frac{Z_{L,i}(\pi/2)}{Z_L},
  \qquad
  U_{L,i} = \beta \Upsilon_{L,i} = -\left.\frac{\mathrm d^2}{\mathrm d\theta^2}\log Z_{L,i}(\theta)\right|_{\theta=0}.
\end{equation}
In the Lean specification \code{Challenge.lean}, the real part in~\eqref{eq:xy-twisted} is included in the raw definition of \(Z_{L,i}(\theta)\), and Proposition~\ref{prop:xy-basics}(2) proves that the complex trace itself is already real and strictly positive for all \(\theta \in \R\), and that both derivatives exist at \(\theta = 0\).

Because the twist in~\eqref{eq:xy-DU} applies a total phase angle around a periodic direction and sums over all winding sectors, the resulting equilibrium twist curvature can differ from the bulk superfluid stiffness even in the thermodynamic limit at fixed aspect ratio~\cite{ps2000} (tested numerically for \(S = 1/2\) in~\cite{melko2004}). For a square torus, the spin-wave prediction at criticality is \(U_L \to 0.636508\ldots\)~\cite[Eqs.~(30)--(31)]{hasenbusch2005}, slightly below the bulk Nelson--Kosterlitz value \(2/\pi\)~\cite{nk1977}; our lower bounds in Theorem~\ref{thm:dichotomy} certify a uniform positive stiffness floor rather than either critical value.

\begin{proposition}[Model faithfulness and thermal twist response; \code{model_faithfulness}, \code{thermal_response}]\label{prop:xy-basics}
For every \(m, n \in \Nat\) (\(S = (m+1)/2\), \(L = n+4\)), every \(J > 0\), every \(\beta > 0\), and each axis \(i \in \{0, 1\}\):
\begin{enumerate}
  \item The graph \(\Lambda_L\) has \(L^2\) sites, \(2L^2\) simple undirected bonds, and \((m+2)^{L^2}\) product basis states. Distinct-site operators commute (\([S_x^-, S_y^+] = 0\) for \(x \neq y\)), and at every site \(x \in \Lambda_L\) the spin algebra holds:
  \[
    [S_x^z, S_x^+] = S_x^+, \qquad
    [S_x^+, S_x^-] = 2 S_x^z, \qquad
    (S_x^z)^2 + \frac{1}{2}(S_x^+ S_x^- + S_x^- S_x^+) = S(S+1)\,\Id.
  \]
  Moreover, \(H_L\) is nonzero and real symmetric, and equals \(-J\sum_{e\in E_L}(S_{\mathrm{tip}(e)}^+ S_{\mathrm{base}(e)}^- + S_{\mathrm{base}(e)}^+ S_{\mathrm{tip}(e)}^-)\).
  \item The partition function satisfies \(Z_L \ge (m+2)^{L^2} > 0\), and \(G_L(x) > 0\) for all \(x \in \Lambda_L\). For every \(\theta \in \R\), \(H_{L,i}(\theta)\) is Hermitian, \(\Tr(\ee^{-\beta H_{L,i}(\theta)}) = Z_{L,i}(\theta) \in \R\), \(0 < Z_{L,i}(\theta) \le Z_L\), and \(Z_{L,i}(-\theta) = Z_{L,i}(\theta)\). Furthermore, \(Z_{L,i}(0) = Z_L\), \(Z_{L,i}\) is \(2\pi\)-periodic, \(\theta \mapsto \log Z_{L,i}(\theta)\) is differentiable on \(\R\) with first derivative \(0\) and second derivative \(-U_{L,i}\) at \(\theta = 0\), and
  \begin{equation}\label{eq:D-le-U}
    0 < D_{L,i} < 1, \qquad D_{L,i} \le U_{L,i}.
  \end{equation}
\end{enumerate}
\end{proposition}

\subsection{Quantum XY theorems}\label{subsec:xy-theorems}

The all-spin phase classification is governed by the unique algebraic threshold \(\alpha \in (7/40, 9/50)\) solving
\begin{equation}\label{eq:alpha-eq}
  \bigl(2(1-\alpha)^2 - 1\bigr)^2 = \alpha(1-\alpha)^2
  \qquad (\alpha \approx 0.17919),
\end{equation}
and by the even-period mass functional
\begin{equation}\label{eq:mass-def}
  \mu_i(S, J, \beta) = \sup_{k \in \Nat} \frac{1}{2k + 4} \log\frac{\alpha}{D_{2k+4,i}}.
\end{equation}

For fixed \((S, J, \beta, i)\), we define the following phase predicates (which apply to \emph{all} periods \(L = n + 4 \ge 4\), both even and odd):
\begin{itemize}
  \item \emph{Exponential decay at rate \(r > 0\):} there exists \(C > 0\) (independent of \(L\) and \(x\)) such that for every \(L \ge 4\),
  \begin{equation}\label{eq:exp-pred}
    G_L(x) \le C \ee^{-r R(x)} \quad (\forall x \in \Lambda_L),
    \qquad
    U_{L,i} \le C L^2 \ee^{-r L}.
  \end{equation}
  \item \emph{Massive (exponential) phase:} \(\mu_i > 0\), exponential decay~\eqref{eq:exp-pred} holds for every \(0 < r < \mu_i\), and \(\lim_{L\to\infty} U_{L,i} = 0\).
  \item \emph{Algebraic (critical) phase:} \(\mu_i = 0\), there exist constants \(c, C, \eta > 0\) (independent of \(L\) and \(x\)) such that for every \(L \ge 4\),
  \begin{equation}\label{eq:alg-pred}
    U_{L,i} \ge \frac{2}{25}, \qquad
    \frac{c}{(1 + R(x))^8} \le G_L(x) \le C(1 + R(x))^{-\eta} \quad (\forall x \in \Lambda_L),
  \end{equation}
  and \(\lim_{L\to\infty} O_L = 0\).
\end{itemize}

\begin{theorem}[Finite-box mass criterion and exact even-period rates; \code{mass_criterion}]\label{thm:mass}
Equation~\eqref{eq:alpha-eq} has a unique solution \(\alpha\) in \((7/40, 9/50)\). For every \(S \in \frac{1}{2}\Nat_+\), \(J > 0\), \(\beta > 0\), and \(i \in \{0,1\}\):
\begin{enumerate}
  \item \(\mu_i = \mu_i(S,J,\beta)\) is finite, nonnegative, and axis-independent (\(\mu_0 = \mu_1 =: \mu\)).
  \item For every \(r \in \R\), \(r < \mu\) if and only if there exists an even period \(N = 2k + 4\) with \(D_{N,i} < \alpha \ee^{-rN}\). In particular, \(\mu = 0\) if and only if \(D_{N,i} \ge \alpha\) for every even \(N \ge 4\).
  \item For fixed \((S, J, i)\), the massive set \(\{\beta > 0 : \mu(S,J,\beta) > 0\}\) is open in \(\R\).
  \item Both the quarter-twist deficit and the dimensionless helicity modulus attain \(\mu\) as their exact even-period logarithmic decay rate:
  \begin{equation}\label{eq:exact-rates}
    \lim_{\substack{L \to \infty \\ L\ \mathrm{even}}} \frac{-\log D_{L,i}}{L}
    = \lim_{\substack{L \to \infty \\ L\ \mathrm{even}}} \frac{-\log U_{L,i}}{L}
    = \mu.
  \end{equation}
\end{enumerate}
\end{theorem}

For comparison, in the classical planar XY model Durand and Lammers~\cite[Theorem~1.4]{durand2026} identify the inverse correlation length with the right derivative at zero slope of the dual height free energy; here Theorem~\ref{thm:mass} identifies \(\mu\) with the exact even-period logarithmic decay rate of \(D_{L,i}\) and \(U_{L,i}\), while whether \(\mu\) coincides with the inverse correlation length of the infinite-volume quantum model remains a separate question.

\begin{theorem}[All-spin fixed-temperature dichotomy; \code{all_spin_dichotomy}]\label{thm:dichotomy}
For every \(S \in \frac{1}{2}\Nat_+\), every \(J > 0\), every finite \(\beta > 0\), and each axis \(i \in \{0, 1\}\), the quantum XY model lies in \emph{exactly one} of the massive phase or the algebraic phase. Moreover:
\begin{enumerate}
  \item The massive phase is equivalent to each of the following conditions: (a) \(D_{N,i} < \alpha\) for some even \(N \ge 4\); (b) \(\lim_{L\to\infty} U_{L,i} = 0\); (c) exponential decay~\eqref{eq:exp-pred} holds for some \(r > 0\).
  \item The algebraic phase is equivalent to the two-sided power-law and stiffness predicate~\eqref{eq:alg-pred} together with \(O_L \to 0\). Whenever the algebraic phase holds,
  \begin{equation}\label{eq:stiff-floors}
    U_{L,i} \ge \alpha \quad (\forall\text{ even } L \ge 4),
    \qquad
    U_{L,i} > \frac{2}{25} = 0.08 \quad (\forall L \ge 4).
  \end{equation}
\end{enumerate}
\end{theorem}

Notice that Theorem~\ref{thm:dichotomy} imposes no lower bound on the spin \(S\) (it includes \(S = 1/2\)) and requires no monotonicity in \(\beta\). In particular, at any fixed \(\beta > 0\), if \(U_{L,i}\) remains bounded away from zero along an unbounded sequence of periods along a single axis, then the massive phase is impossible at that \(\beta\) and the full algebraic phase at that temperature (including both axes and all odd and even periods) follows automatically.

\begin{theorem}[All-temperature power-law upper bound and absence of condensation; \code{power_law}]\label{thm:power-law}
For every \(S \in \frac{1}{2}\Nat_+\), \(J > 0\), \(\beta > 0\), every \(L \ge 4\), and every \(x \in \Lambda_L\), with \(A = S + \half\),
\begin{equation}\label{eq:xy-power-upper}
  G_L(x) \le A^2 \bigl(1 + d(x)\bigr)^{-1/[128(1 + \beta J A^2)]},
\end{equation}
and the condensate density vanishes along all periods: \(\lim_{L\to\infty} O_L = 0\).
\end{theorem}

\begin{theorem}[Explicit high-temperature exponential phase; \code{high_temperature}]\label{thm:high-temp}
For every \(S \in \frac{1}{2}\Nat_+\), \(J > 0\), and \(\beta > 0\) satisfying \(\beta J A^2 \le 1/32\), the model lies in the massive phase along both axes, and for every \(L \ge 4\), every \(x \in \Lambda_L\), and each \(i \in \{0, 1\}\),
\begin{equation}\label{eq:xy-hot}
  G_L(x) \le 2 A^2 \, 2^{-R(x)},
  \qquad
  U_{L,i} \le 16 L^2 \, 2^{-L}.
\end{equation}
\end{theorem}

\begin{theorem}[Fixed-spin positive-temperature BKT transition; \code{bkt_transition}]\label{thm:bkt-transition}
For every spin \(S \in \frac{1}{2}\Nat_+\) with \(S \ge 196\) and every coupling \(J > 0\), the same fixed Hamiltonian \(H_L\) undergoes a positive-temperature BKT transition:
\begin{enumerate}
  \item There exist transition endpoints \(0 < u \le v < \infty\) such that for both axes \(i \in \{0, 1\}\), every \(\beta \in (0, u)\) lies in the massive phase, \(\beta = u\) and every \(\beta \in [v, \infty)\) lie in the algebraic phase, and for every \(s < v\) there exists \(\beta \in (s, v)\) with \(\beta > 0\) lying in the massive phase.
  \item In addition, the algebraic phase holds along both axes on the unbounded low-temperature half-lines given by the sufficient conditions
  \begin{equation}\label{eq:xy-cold-rays}
    \beta J \ge 13 \ \ (S \ge 196),
    \qquad
    \beta J \ge \frac{8}{5} \ \ (S \ge 500),
    \qquad
    \beta J \ge 1 \ \ (S \ge 700).
  \end{equation}
\end{enumerate}
(The Lean theorem \code{bkt_transition} also records the existential large-spin statement \(\exists S \in \frac{1}{2}\Nat_+\) having a transition for all \(J > 0\), which is strengthened explicitly to every \(S \ge 196\) in~(1)--(2).)
\end{theorem}

For example, at \(S = 196\) (\(A = 393/2\)) and any fixed \(J > 0\), \(32 A^2 = 1{,}235{,}592\), so \(0 < \beta J \le 1/1{,}235{,}592\) lies in the exponential phase and \(\beta J \ge 13\) lies in the algebraic phase.

\subsection{Soft-core Bose--Hubbard model}\label{subsec:bose-model}

We next consider soft-core lattice bosons on \(\Lambda_L\) (\(L = n + 4 \ge 4\)) with fixed hopping \(t = 1\), on-site repulsion \(\Uint = 2\), and chemical potential \(\muchem = 2\nu - 1\) parametrized by an integer well center \(\nu \in \Nat\). Including the additive constant \(\nu^2\) per site so that the on-site potential is nonnegative, the formal Hamiltonian is
\begin{equation}\label{eq:bose-H}
  H_L^{(\nu)} = -\sum_{a \in \vec E_L} b_{\mathrm{dst}(a)}^\dagger b_{\mathrm{src}(a)}
                + \sum_{x \in \Lambda_L} (n_x - \nu)^2,
\end{equation}
where \((n_x - \nu)^2 = n_x(n_x - 1) - (2\nu - 1)n_x + \nu^2\). To define the full-Fock thermal expectations rigorously from finite-dimensional matrices, we introduce a local occupation ceiling \(m + 1\) (\(m \in \Nat\)) on \(\mathcal H_{m,L} = (\C^{m+2})^{\otimes \Lambda_L}\), where the truncated creation matrix \(b_{x,m}^\dagger\) sends \(\tau(x) \mapsto \tau(x) + 1\) with amplitude \(\sqrt{\tau(x) + 1}\) (for \(\tau(x) \le m\)), \(M_{x,y}^{(m)} = b_{x,m}^\dagger b_{y,m}\), and \(W_{x,m}^{(\nu)} = \diag((\sigma(x) - \nu)^2)\). The truncated Hamiltonian \(H_{L,m}^{(\nu)}\) and seam-twisted Hamiltonian \(H_{L,m,i}^{(\nu)}(\theta)\) (obtained by multiplying each hopping arc \(a\) by \(\ee^{\ii\theta\,\mathrm{cross}_i(a)}\)) yield
\[
  Z_{L,m}^{(\nu)} = \Tr\bigl(\ee^{-\beta H_{L,m}^{(\nu)}}\bigr), \qquad
  N_{L,m}^{(\nu)}(x) = \Tr\bigl(\ee^{-\beta H_{L,m}^{(\nu)}} M_{0,x}^{(m)}\bigr), \qquad
  Z_{L,m,i}^{(\nu)}(\theta) = \re\Tr\bigl(\ee^{-\beta H_{L,m,i}^{(\nu)}(\theta)}\bigr).
\]
At each fixed \(L \ge 4\), \(\nu \in \Nat\), \(\beta > 0\), and \(\theta \in \R\), the untruncated quantities are defined by removing the local ceiling \(m \to \infty\):
\begin{equation}\label{eq:bose-limits}
  Z_L^{(\nu)} = \lim_{m\to\infty} Z_{L,m}^{(\nu)}, \qquad
  G_L^{(\nu)}(x) = \frac{\lim_{m\to\infty} N_{L,m}^{(\nu)}(x)}{Z_L^{(\nu)}}, \qquad
  Z_{L,i}^{(\nu)}(\theta) = \lim_{m\to\infty} Z_{L,m,i}^{(\nu)}(\theta),
\end{equation}
and the dimensionless helicity modulus is
\begin{equation}\label{eq:bose-U}
  U_{L,i}^{(\nu)} = -\left.\frac{\mathrm d^2}{\mathrm d\theta^2}\log Z_{L,i}^{(\nu)}(\theta)\right|_{\theta=0}.
\end{equation}
Independently, for each total particle number \(k \in \Nat\), let \(\mathcal S_{L,k} = \{\sigma : \Lambda_L \to \{0,\dots,k\} \mid \sum_x \sigma(x) = k\}\) be the canonical \(k\)-particle sector, on which \(H_{L,k}^{(\nu)}\), \(M_{0,x}^{(k)}\), and \(H_{L,k,i}^{(\nu)}(\theta)\) restrict to finite-dimensional sector matrices \(H_{L;k}^{(\nu)}\), \(M_{0,x;k}\), and \(H_{L,i;k}^{(\nu)}(\theta)\).

\begin{theorem}[Full-Fock sector summation and faithful matrix elements; \code{full_fock}]\label{thm:full-fock}
For every \(L \ge 4\):
\begin{enumerate}
  \item Every unconstrained occupation configuration \(f : \Lambda_L \to \Nat\) belongs to a unique canonical sector \(\mathcal S_{L,k}\) (with \(k = \sum_x f(x)\)). Each \(\mathcal S_{L,k}\) is nonempty, and on \(\mathcal S_{L,k}\) the hopping operator \(M_{x,y;k}\) has exact bosonic matrix elements \(\sqrt{\sigma(x)}\sqrt{\tau(y)}\) whenever \(\sigma + \delta_y = \tau + \delta_x\) and \(0\) otherwise.
  \item For every \(\nu \in \Nat\) and \(\beta > 0\), \(Z_L^{(\nu)} \ge 1\), all limits in~\eqref{eq:bose-limits} exist, \(G_L^{(\nu)}(x) > 0\) with \(\lim_{m\to\infty} N_{L,m}^{(\nu)}(x)/Z_{L,m}^{(\nu)} = G_L^{(\nu)}(x)\), each sector twisted Hamiltonian \(H_{L,i;k}^{(\nu)}(\theta)\) is Hermitian, and the untruncated quantities equal the convergent sums over all particle-number sectors:
  \begin{align}
    Z_L^{(\nu)} &= \sum_{k=0}^\infty \Tr\bigl(\ee^{-\beta H_{L;k}^{(\nu)}}\bigr), \qquad
    G_L^{(\nu)}(x)\,Z_L^{(\nu)} = \sum_{k=0}^\infty \Tr\bigl(\ee^{-\beta H_{L;k}^{(\nu)}} M_{0,x;k}\bigr), \nonumber\\
    Z_{L,i}^{(\nu)}(\theta) &= \sum_{k=0}^\infty \Tr\bigl(\ee^{-\beta H_{L,i;k}^{(\nu)}(\theta)}\bigr) \in \R \qquad (\forall \theta \in \R, \; i \in \{0,1\}).\label{eq:fock-sums}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{theorem}[Untruncated twist response and stiffness convergence; \code{bose_response}]\label{thm:bose-response}
For every \(L \ge 4\), \(\nu \in \Nat\), \(\beta > 0\), and \(i \in \{0, 1\}\): \(0 < Z_{L,i}^{(\nu)}(\theta) \le Z_L^{(\nu)}\) and \(Z_{L,i}^{(\nu)}(-\theta) = Z_{L,i}^{(\nu)}(\theta)\) for all \(\theta \in \R\); \(Z_{L,i}^{(\nu)}(0) = Z_L^{(\nu)}\) and \(Z_{L,i}^{(\nu)}\) is \(2\pi\)-periodic; \(\theta \mapsto \log Z_{L,i}^{(\nu)}(\theta)\) is differentiable on \(\R\) with first derivative \(0\) and second derivative \(-U_{L,i}^{(\nu)}\) at \(\theta = 0\); \(U_{L,i}^{(\nu)} > 0\); and the truncated curvatures converge to the full-Fock modulus:
\begin{equation}\label{eq:bose-U-conv}
  \lim_{m\to\infty} \frac{-\left.\partial_\theta^2 Z_{L,m,i}^{(\nu)}(\theta)\right|_{\theta=0}}{Z_{L,m}^{(\nu)}} = U_{L,i}^{(\nu)}.
\end{equation}
\end{theorem}

\begin{theorem}[All-temperature power-law upper bound and absence of condensation; \code{bose_power_law}]\label{thm:bose-power}
For every \(\nu \in \Nat\) and every finite \(\beta > 0\), there exist constants \(C, \eta > 0\) (independent of \(L\) and \(x\)) such that for every \(L \ge 4\) and \(x \in \Lambda_L\),
\[
  G_L^{(\nu)}(x) \le C\bigl(1 + R(x)\bigr)^{-\eta},
  \qquad
  \lim_{L\to\infty} \frac{1}{L^2}\sum_{x \in \Lambda_L} G_L^{(\nu)}(x) = 0.
\]
\end{theorem}

To formulate the Bose--Hubbard transition without assuming an all-temperature dichotomy, we define two mutually exclusive regimes for fixed \((\nu, \beta)\):
\begin{itemize}
  \item \emph{Short-range (exponential) regime:} there exist \(C, r > 0\) such that \(G_L^{(\nu)}(x) \le C \ee^{-r R(x)}\) and \(U_{L,i}^{(\nu)} \le C L^2 \ee^{-r L}\) for all \(L \ge 4\), \(x \in \Lambda_L\), and \(i \in \{0,1\}\), and \(\lim_{L\to\infty} U_{L,i}^{(\nu)} = 0\).
  \item \emph{Algebraic superfluid regime:} there exist \(c, d, p > 0\) such that \(U_{L,i}^{(\nu)} \ge d\) and \(G_L^{(\nu)}(x) \ge c(1 + R(x))^{-p}\) for all \(L \ge 4\), \(x \in \Lambda_L\), and \(i \in \{0,1\}\) (combined with the all-temperature upper bound and \(O_L \to 0\) of Theorem~\ref{thm:bose-power}).
\end{itemize}

\begin{theorem}[Positive-temperature BKT transition in the untruncated Bose--Hubbard model; \code{bose_bkt}]\label{thm:bose-bkt}
The following hold for the grand-canonical full-Fock Bose--Hubbard model~\eqref{eq:bose-H}:
\begin{enumerate}
  \item \emph{Disjointness:} For every \(\nu \in \Nat\) and \(\beta > 0\), the short-range and algebraic regimes are mutually exclusive.
  \item \emph{High-temperature exponential phase:} For every \(\nu \in \Nat\) and every \(0 < \beta \le [1024(10^8 + \nu)]^{-1}\), the model lies in the short-range regime, and for all \(L \ge 4\), \(x \in \Lambda_L\), and \(i \in \{0,1\}\),
  \begin{equation}\label{eq:bose-hot}
    G_L^{(\nu)}(x) \le 2\beta^{-1}\,2^{-R(x)},
    \qquad
    U_{L,i}^{(\nu)} \le 16 L^2\,2^{-L}.
  \end{equation}
  \item \emph{Low-temperature algebraic ray and transition endpoints:} For every fixed integer center \(\nu \ge 2^{15456}\):
  \begin{enumerate}
    \item For every \(\beta \ge 1\), the model lies in the algebraic regime, with uniform bounds valid for all \(L \ge 4\), \(x \in \Lambda_L\), and \(i \in \{0,1\}\):
    \begin{equation}\label{eq:bose-cold}
      U_{L,i}^{(\nu)} \ge \frac{3}{10},
      \qquad
      G_L^{(\nu)}(x) \ge \frac{\nu}{9}\bigl(1 + R(x)\bigr)^{-1/2048}.
    \end{equation}
    \item There exist endpoints \(0 < u \le v \le 1\) such that \((0, u)\) lies in the short-range regime, \((v, \infty)\) lies in the algebraic regime, and neither interval can be extended: for every \(s > u\) there exists \(\beta \in [u, s)\) outside the short-range regime, and for every \(s < v\) there exists \(\beta > 0\) with \(s < \beta \le v\) outside the algebraic regime.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Limits and scope}\label{subsec:limits}

The order of quantifiers and limits is fixed identically throughout: (i) fix the microscopic interaction, either \((S, J)\) for quantum XY or \((t=1, \Uint=2, \nu)\) for Bose--Hubbard, and fix a finite positive inverse temperature \(0 < \beta < \infty\); (ii) at each finite period \(L \ge 4\), form the exact thermal trace (removing the local occupation ceiling \(m \to \infty\) in the Bose--Hubbard model at fixed \(L, \nu, \beta, \theta\)); (iii) differentiate \(\log Z_{L,i}(\theta)\) with respect to \(\theta\) at \(\theta = 0\) at fixed finite \(L\); (iv) finally take \(L \to \infty\) (even \(L\) for the mass \(\mu\) and logarithmic rates~\eqref{eq:exact-rates}; all integer \(L \ge 4\) for all phase bounds, \(U_{L,i} \to 0\), and \(O_L \to 0\)). Nowhere is \(\beta \to \infty\) taken jointly with \(L \to \infty\), nor is \(\partial_\theta^2\) exchanged with \(L \to \infty\). The chemical potential \(\muchem = 2\nu - 1\) is held fixed rather than prescribing the mean density.

The theorems leave open whether \(u = v\) (ruling out re-entry), whether the quantum models exhibit the predicted stiffness jump and critical exponents, whether the algebraic phase persists down to small spins such as \(S = 1/2\), and whether an all-temperature dichotomy holds for Bose--Hubbard. The well-center threshold \(\nu \ge 2^{15456}\) is a sufficient condition arising from our clock estimates, rather than an estimate of a critical density or a requirement that the mean filling equal \(\nu\).

\section{Word Expansions and Upper Bounds}\label{sec:high-power}

This section establishes the finite-volume thermal representation underlying Proposition~\ref{prop:xy-basics}(2), proves the exponential lower bound on \(D_L\) that makes \(\mu\) finite, and derives both the all-temperature power-law upper bound (Theorem~\ref{thm:power-law}) and the high-temperature exponential phase (Theorem~\ref{thm:high-temp}). Set \(c = \beta J > 0\) and recall \(A = S + \half = (m + 2)/2\).

\subsection{Positive word expansion}\label{subsec:words}

Write \(T_a = S_{\mathrm{dst}(a)}^+ S_{\mathrm{src}(a)}^-\) for the hopping operator on a directed arc \(a \in \vec E_L\), so that \(-\beta H_L = c\sum_{a \in \vec E_L} T_a\). Every matrix entry of \(T_a\) in the occupation basis is nonnegative, bounded above by \(A^2\) because \((q+1)(m+1-q) \le (m+2)^2/4 = A^2\) for all \(q \in \{0,\dots,m\}\). Expanding \(\ee^{-\beta H_L}\) and \(\ee^{-\beta H_{L,i}(\theta)}\) in powers of \(c\) expresses all traces as absolutely convergent sums over finite directed words \(w = (a_1,\dots,a_\ell) \in \vec E_L^\ell\) (\code{Words}, \code{Fourier}):
\begin{equation}\label{eq:word-weight}
  \mathrm{wt}(w) = \frac{c^{\ell}}{\ell!}\,\Tr(T_{a_1}\cdots T_{a_\ell}) \ge 0,
  \qquad
  W_i(w) = \sum_{j=1}^{\ell} \mathrm{cross}_i(a_j) \in \Z.
\end{equation}
The winding number \(W_i(w)\) is the net number of seam crossings along axis \(i\). Reversing every arc in \(w\) (and the word order) preserves the trace because \(T_{\bar a} = T_a^{\mathsf T}\) and negates \(W_i(w)\). Hence the complex trace of \(\ee^{-\beta H_{L,i}(\theta)}\) is real and even in \(\theta\):
\begin{equation}\label{eq:twisted-cos}
  Z_{L,i}(\theta) = \sum_{w} \mathrm{wt}(w)\,\cos\bigl(\theta W_i(w)\bigr) \le \sum_w \mathrm{wt}(w) = Z_L.
\end{equation}
The empty word contributes \(\Tr(\Id) = (m+2)^{L^2}\), giving \(Z_L \ge (m+2)^{L^2}\). A single hopping chain along a shortest path from \(0\) to \(x\) produces a strictly positive term in \(G_L(x)\), and a single closed path wrapping once around the torus yields a word with \(W_i(w) = 1\) and strictly positive trace, giving \(D_{L,i} > 0\) (\code{Particle}). Since \(\abs{W_i(w)} \le \ell\), the first and second \(\theta\)-derivatives of~\eqref{eq:twisted-cos} are dominated termwise by convergent series (\code{Moments}, \code{AngleLaw}), establishing \(C^2\)-smoothness of \(\log Z_{L,i}(\theta)\) near \(0\) and the Pollock--Ceperley winding-number identities~\cite{pollock1987} (\code{Variance}):
\begin{equation}\label{eq:winding-id}
  U_{L,i} = \frac{1}{Z_L}\sum_w \mathrm{wt}(w)\,W_i(w)^2 = \E[W_i^2],
  \qquad
  D_{L,i} = \E\bigl[1 - \cos(\tfrac{\pi}{2} W_i)\bigr].
\end{equation}
Because \(1 - \cos(\pi z/2) \le z^2\) for every integer \(z \in \Z\) (trivial for \(z \in \{-1, 0, 1\}\), and \(1 - \cos(\cdot) \le 2 \le 4 \le z^2\) for \(\abs{z} \ge 2\)), termwise comparison immediately gives \(D_{L,i} \le U_{L,i}\) in~\eqref{eq:D-le-U}. Strict positivity of \(Z_{L,i}(\theta)\) for all \(\theta \in \R\) follows from the Hermiticity of \(H_{L,i}(\theta)\) and the positivity of eigenvalues of \(\ee^{-\beta H_{L,i}(\theta)}\) (\code{Twist}).

To ensure that the mass \(\mu_i\) in~\eqref{eq:mass-def} is finite, we isolate a single lattice row \(P\) parallel to axis \(i\) (containing \(L\) sites and \(L\) directed arcs wrapping once around the torus) and decouple \(P\) from its complement \(P^c\) (\code{Cut}, \code{RowFloor}). Writing \(Z_X(\theta) = \Tr_{\mathcal H_X}(\ee^{-\beta H_X(\theta)})\) and \(\Delta_X = Z_X(0) - Z_X(\pi/2) \ge 0\) for the subsystem traces on \(X \in \{P, P^c\}\), monotonicity of the unnormalized deficit in the bond couplings yields
\[
  \Delta_{\mathrm{full}} \ge \Delta_{P \sqcup P^c}
  = \Delta_P Z_{P^c}(0) + Z_P(\pi/2)\Delta_{P^c}
  \ge \Delta_P Z_{P^c}(0),
\]
so winding cancellation from \(P^c\) is avoided cleanly. Removing all arcs touching \(P\) (at most \(8L\) arcs) bounds \(Z_L \le \exp(8 L c A^2)\,(m+2)^L Z_{P^c}(0)\), while on the isolated row \(P\) we retain all \(L!\) permutations of the \(L\) directed hops encircling the torus once. Every permutation has \(W_i = 1\), so \(1 - \cos(\pi W_i/2) = 1\), summing all \(L!\) permutations cancels the \(1/L!\) factorial weight in~\eqref{eq:word-weight}, and each closed route has reduced trace at least \(1\), giving \(\Delta_P \ge c^L\). Dividing by the upper bound on \(Z_L\) cancels \(Z_{P^c}(0)\) and yields the uniform exponential floor
\begin{equation}\label{eq:D-floor}
  D_{L,i} \ge \exp\!\left[-L\left(8 c A^2 - \log\frac{c}{m + 2}\right)\right]
\end{equation}
for all \(L \ge 4\). Taking \(L^{-1}\log(\alpha/D_{L,i})\) shows that the supremum~\eqref{eq:mass-def} is bounded above by \(8 c A^2 - \log(c/(m+2)) + (\log\alpha)_+/4 < \infty\). Since \(D_{L,i} < 1\) and \(2k + 4 \to \infty\), \(\mu_i \ge 0\).

\subsection{All-temperature power-law decay}\label{subsec:power-upper}

The power-law upper bound in Theorem~\ref{thm:power-law} uses the complex-rotation method introduced by McBryan and Spencer~\cite{mcbryan1977} for classical spins (and extended to long-range \(SO(N)\) models in~\cite{ito1982} and fermionic Hubbard models in~\cite{koma1992}). For quantum spins with continuous symmetry, transverse power-law bounds were proved by Fr\"ohlich and Ueltschi~\cite[Theorem~5.2]{fu2015} and Benassi, Fr\"ohlich, and Ueltschi~\cite[Theorem~6.1]{bfu2017}; here we derive explicit square-torus constants directly from finite-dimensional matrix product formulas (\code{ProductLimit}, \code{TraceBoard}, \code{SymmetricPart}, \code{Gauge}, \code{Radial}, \code{Power}).

\begin{lemma}[Symmetric-part trace bound and real gauge conjugation]\label{lem:gauge}
For any real field \(f : \Lambda_L \to \R\) satisfying \(\abs{\nabla_a f} := \abs{f(\mathrm{dst}(a)) - f(\mathrm{src}(a))} \le 1\) on every arc \(a \in \vec E_L\),
\begin{equation}\label{eq:gauge-upper}
  G_L(x) \le A^2 \exp\!\left(c A^2 \sum_{a \in \vec E_L} (\nabla_a f)^2 - \bigl(f(x) - f(0)\bigr)\right).
\end{equation}
\end{lemma}

\begin{proof}[Proof outline]
Define the tilted generator \(K_f = c\sum_{a \in \vec E_L} \ee^{\nabla_a f} T_a\). For every word \(w\) with \(\Tr(T_w S_0^+ S_x^-) \neq 0\), charge conservation implies \(\sum_{a \in w} \nabla_a f = f(x) - f(0)\), so
\[
  \Tr\bigl(\ee^{K_f} S_0^+ S_x^-\bigr) = \ee^{f(x) - f(0)} \Tr\bigl(\ee^{-\beta H_L} S_0^+ S_x^-\bigr).
\]
For any finite family of matrices closed under transpose, repeated reflection of maximal-trace even words combined with the Lie--Trotter product formula bounds the trace of \(\ee^{K_f} S_0^+ S_x^-\) by \(A^2 \Tr(\ee^{(K_f + K_f^{\mathsf T})/2})\). Because \(\nabla_{\bar a} f = -\nabla_a f\), the symmetric part equals \(-\beta H_L + \Delta K\), where \(\Delta K = c\sum_a (\cosh(\nabla_a f) - 1)\,T_a\) is entrywise nonnegative and symmetric. Since \(\cosh u - 1 \le u^2\) for \(\abs{u} \le 1\), we obtain
\[
  \Tr\bigl(\ee^{-\beta H_L + \Delta K}\bigr)
  \le \exp\bigl(\norm{\Delta K}_\infty\bigr)\,Z_L
  \le \exp\!\left(A^2 \sum_{a \in \vec E_L} c\bigl(\cosh(\nabla_a f) - 1\bigr)\right) Z_L.
\]
Combining these inequalities yields~\eqref{eq:gauge-upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power-law}]
For \(d \in \Nat\), let \(H_d = \sum_{k=0}^{d-1} (2k+1)^{-1}\). Induction on \(d\) gives \(\log(1 + d) \le 2 H_d\). Fix \(x \in \Lambda_L\) and choose the truncated radial shell field \(f(y) = t H_{\min(R(x), R(y))}\) with \(t = 4\eta_0\) and \(\eta_0 = [64(1 + c A^2)]^{-1} \in (0, 1/4]\). Because \(R(\mathrm{dst}(a))\) and \(R(\mathrm{src}(a))\) differ by at most \(1\), \(\abs{\nabla_a f} \le t \le 1\), and the number of directed arcs crossing between shells \(R = k\) and \(R = k+1\) is at most \(8(2k+1)\) (\code{Shell}, \code{Radial}). Thus
\[
  \sum_{a \in \vec E_L} (\nabla_a f)^2 \le \sum_{k=0}^{R(x)-1} 8(2k+1)\,\frac{t^2}{(2k+1)^2} = 8 t^2 H_{R(x)},
\]
while \(f(x) - f(0) = t H_{R(x)}\). Since \(8 c A^2 t \le 1/2\),~\eqref{eq:gauge-upper} gives
\[
  G_L(x) \le A^2 \exp\!\bigl(-\tfrac{1}{2} t H_{R(x)}\bigr)
         = A^2 \exp\!\bigl(-2\eta_0 H_{R(x)}\bigr)
         \le A^2 (1 + R(x))^{-\eta_0}.
\]
Because the periodic graph distance obeys \(1 + d(x) \le 1 + 2 R(x) \le (1 + R(x))^2\), we obtain \(G_L(x) \le A^2 (1 + d(x))^{-\eta_0/2}\), which is~\eqref{eq:xy-power-upper}. Finally, for any cutoff radius \(k \in \Nat\), splitting the spatial sum into the ball \(\{R(x) < k\}\) (at most \((2k+1)^2\) sites with \(G_L(x) \le A^2\)) and its exterior gives
\[
  O_L \le \frac{(2k+1)^2 A^2}{L^2} + A^2 (1 + k)^{-\eta_0}.
\]
Choosing \(k\) large and then \(L \to \infty\) proves \(\lim_{L\to\infty} O_L = 0\).
\end{proof}

\subsection{High-temperature exponential decay}\label{subsec:high-temp}

High-temperature exponential clustering for local spin observables follows, for example, from the cluster expansion in~\cite[Theorem~3.2]{fu2015}; here a single witness-path argument controls both the equal-time two-point function and the winding variance simultaneously.

In the high-temperature regime \(c A^2 \le 1/32\), any contributing word in \(\Tr(\ee^{-\beta H_L} S_0^+ S_x^-)\) must transport a unit of spin charge from \(0\) to \(x\); decomposing the arc multiset of the word extracts a directed lattice walk starting at \(0\) of length at least \(R(x)\), whose length-\(R(x)\) prefix is indexed by a \(4\)-ary direction code (\code{Trail}, \code{Codes}). Similarly, any word contributing to \(U_{L,i} = \E[W_i^2]\) has \(W_i(w) \neq 0\), so its arc multiset contains a closed directed walk of length at least \(L\) starting at some site \(y \in \Lambda_L\), whose length-\(L\) prefix is indexed by a starting site and a \(4\)-ary code (\code{WindTrail}, \code{Codes}).

Given a fixed length-\(r\) prefix code \(v\), amplifying the coupling of each distinct arc appearing in \(v\) by a factor of \(16\) (using \(16 c A^2 \le 1/2\) when \(c A^2 \le 1/32\)) multiplies the weight of every word containing \(v\) by at least \(16^r\) while increasing the untwisted trace by at most \(2\cdot 2^r\) (\code{Marked}, \code{MarkCost}, \code{Witness}). For \(G_L(x)\) (with no flux tilt, keeping the operator bound \(A^2\) on \(S_0^+ S_x^-\)), each code contributes at most \(2 A^2 (1/8)^{R(x)} Z_L\). For \(U_{L,i}\), combining the same amplification with a uniform real flux tilt \(\pm 1/L\) along axis \(i\) and the bound \(W_i(w)^2 \le 4\ee^{\abs{W_i(w)}}\) bounds each starting site, code, and sign choice by \(8 (1/8)^L Z_L\) (\code{High}). Summing over the \(4^{R(x)}\) direction codes for \(G_L(x)\) and over the \(2 L^2 \cdot 4^L\) triples of starting site, code, and sign for \(U_{L,i}\) yields
\[
  G_L(x) \le 2 A^2 \cdot 4^{R(x)} (1/8)^{R(x)} = 2 A^2 \, 2^{-R(x)},
  \qquad
  U_{L,i} \le 16 L^2 \cdot 4^L (1/8)^L = 16 L^2 \, 2^{-L}.
\]
In particular, \(U_{L,i} \to 0\) as \(L \to \infty\), which by Theorem~\ref{thm:dichotomy} places \((S, J, \beta)\) in the massive phase along both axes, proving Theorem~\ref{thm:high-temp}.

\section{The All-Spin Dichotomy}\label{sec:dichotomy}

This section proves Theorems~\ref{thm:mass} and~\ref{thm:dichotomy}. The proof rests on three pillars valid for \emph{every} positive spin \(S = (m+1)/2\): (i) an exact two-replica local trace identity producing double-cover partition inequalities on arbitrary graphs; (ii) a pair of spatial doubling inequalities for \(U_L\) (all \(L \ge 4\)) and \(D_L\) (even \(L \ge 4\)) coupled through a compensation ratio \(P_L\); and (iii) a finite-box shell Ward propagation argument converting uniform positive stiffness into pointwise algebraic lower bounds. Figure~\ref{fig:mechanisms} illustrates the geometric mechanisms of Sections~\ref{sec:dichotomy} and~\ref{sec:low-spin}.

\subsection{Two-sheeted cover inequalities}\label{subsec:double-cover}

The two-copy method belongs to Ginibre's framework of correlation inequalities~\cite{ginibre1970}; for the spin-\(1/2\) quantum XY model with pair interactions, Gallavotti~\cite{gallavotti1971} proved Griffiths inequalities, and Benassi, Lees, and Ueltschi~\cite[Theorems~1 and~3]{blu2016} subsequently gave a direct two-copy proof yielding sign inequalities for truncated correlations at \(S = 1/2\) (all temperatures) and \(S = 1\) (ground state), though opposite signs between the two planar spin components prevent direct monotonicity in \(\beta\)~\cite[Corollary~1.2 and discussion preceding Theorem~1.3]{blu2017}.

Consider two independent copies of the quantum XY model on a finite loopless graph \(G=(X,E)\) with \(c=\beta J\ge0\). To derive the cover inequalities and the current bounds of Section~\ref{subsec:ward-lower} at arbitrary spin \(S=(m+1)/2\), we express the two-copy single-site trace in terms of symmetric powers of the four-dimensional fundamental representation (\code{SpinRep}, \code{TraceReduction}, \code{SymDifference}).

\begin{lemma}[Two-replica local trace difference; \code{spin_trace_identity}]\label{lem:sym-diff}
On two copies of spin \(S = (m+1)/2\) at a single site, for any word \(w\) in the two-replica spin letters, the local trace equals the difference of symmetric-power traces of the four-component fundamental representation:
\begin{equation}\label{eq:sym-diff}
  \Tr_{\mathrm{phys}}^{(m)}(w)
  = \begin{cases}
      \mathrm{symTr}_1(w), & m = 0 \; (S = \half),\\
      \mathrm{symTr}_{m+1}(w) - \mathrm{symTr}_{m-1}(w), & m \ge 1.
    \end{cases}
\end{equation}
\end{lemma}

The identity~\eqref{eq:sym-diff} is proved by reducing arbitrary words via spin commutation relations and cyclicity of the trace to diagonal (\(S^z\)) words, where it reduces to an elementary multinomial weight cancellation. Evaluating the symmetric-power difference in the mixed (Bell-type) two-replica basis yields nonnegative local cones (\code{LocalCone}, \code{BellSigns}, \code{WordCone}) that extend multiplicatively across sites and exponentially to thermal traces.

Given any seam subset \(s \subseteq E\) of undirected bonds, let \(\widetilde G_s\) be the two-sheeted cover of \(G\) obtained by taking two copies of \(G\) and crossing the sheets on every bond in \(s\). Let \(Z_G(u)\) denote the partition function on \(G\) with paired complex phase tags \(u\) of modulus at most \(1\), let \(Z_G = Z_G(1)\) be the untwisted partition function, and let \(Z_G(\pi/2; s)\) be the partition function with a quarter-turn twist \(\ee^{\pm\ii\pi/2}\) across \(s\). Expanding in the mixed two-replica basis yields three universal double-cover inequalities (\code{CoverBounds}):
\begin{align}
  Z_{\widetilde G_s} &\le Z_G^2, \label{eq:cov-upper}\\
  Z_G(\pi/2; s)^2 &\le Z_{\widetilde G_s}, \label{eq:cov-lower}\\
  Z_{\widetilde G_s} - Z_{\widetilde G_s}(\widetilde u) &\le Z_G^2 - Z_G(u)^2, \label{eq:cov-loss}
\end{align}
where \(\widetilde u\) lifts the phase tags \(u\) identically to both sheets. Specializing \(G\) to an \(L_1 \times L_2\) rectangular torus and \(s\) to a horizontal seam doubles the horizontal period to \(2L_1 \times L_2\) and adds the two horizontal seam angles (\(u \mapsto 2u\)) while keeping the vertical seam angle \(v\) unchanged (\code{DoubleBox}). Defining the partition ratio \(r(L_1, L_2) = Z_{2L_1,L_2} / Z_{L_1,L_2}^2 \in (0, 1]\) and the directional quarter-twist deficits \(D^x(L_1, L_2) = 1 - Z_{L_1,L_2}(\pi/2, 0)/Z_{L_1,L_2}\) and \(D^y(L_1, L_2) = 1 - Z_{L_1,L_2}(0, \pi/2)/Z_{L_1,L_2}\), inequalities~\eqref{eq:cov-upper}--\eqref{eq:cov-loss} give
\begin{align}
  \bigl(1 - D^x(L_1, L_2)\bigr)^2 &\le r(L_1, L_2) \le 1, \label{eq:rect-ratio}\\
  r(L_1, L_2)\!\left(1 - \frac{Z_{2L_1, L_2}(2u, v)}{Z_{2L_1, L_2}}\right)
  &\le 1 - \left(\frac{Z_{L_1,L_2}(u, v)}{Z_{L_1,L_2}}\right)^2
  \le 2\!\left(1 - \frac{Z_{L_1,L_2}(u, v)}{Z_{L_1,L_2}}\right).\label{eq:rect-loss}
\end{align}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\node[anchor=south west,font=\fontsize{7.4pt}{8.5pt}\selectfont\bfseries,text=linknavy,inner sep=0pt]
  at (0.10,5.66) {(a) Double cover \& doubling};

\begin{scope}
  \clip (0.10,0.25) rectangle (4.95,5.55);
  \fill[white] (0.10,0.25) rectangle (4.95,5.55);

  \draw[dichink,fill=dichfill,line width=0.8pt] (0.42,4.05) rectangle (1.48,5.10);
  \draw[hotink,line width=1.15pt,densely dashed] (1.48,4.05) -- (1.48,5.10);
  \node[font=\fontsize{6.2pt}{7pt}\selectfont,text=dichink] at (0.95,4.58) {\(L \times L\)};
  \node[font=\fontsize{5.5pt}{6pt}\selectfont,text=hotink,anchor=west] at (1.51,4.88) {\(\theta\)};

  \draw[subgray!85,->,line width=0.75pt] (1.82,4.58) -- (2.34,4.58);
  \node[above=1pt,font=\fontsize{5.5pt}{6pt}\selectfont,text=subgray] at (2.08,4.60) {\(r_{L,L}\)};

  \draw[dichink,fill=dichfill,line width=0.8pt] (2.42,4.05) rectangle (4.48,5.10);
  \draw[dichink!45,densely dotted,line width=0.65pt] (3.45,4.05) -- (3.45,5.10);
  \draw[hotink,line width=1.15pt,densely dashed] (4.48,4.05) -- (4.48,5.10);
  \node[font=\fontsize{6.2pt}{7pt}\selectfont,text=dichink] at (3.45,4.58) {\(2L \times L\)};
  \node[font=\fontsize{5.5pt}{6pt}\selectfont,text=hotink,anchor=west] at (4.50,4.58) {\(2\theta\)};

  \draw[subgray!85,->,line width=0.75pt] (3.45,3.98) -- (3.45,3.48);
  \node[right=2pt,font=\fontsize{5.5pt}{6pt}\selectfont,text=subgray] at (3.47,3.73) {\(r_{L,2L}\)};

  \draw[bktink,fill=bktfill,line width=0.85pt] (2.72,1.80) rectangle (4.48,3.40);
  \draw[bktink!45,densely dotted,line width=0.6pt] (3.60,1.80) -- (3.60,3.40);
  \draw[bktink!45,densely dotted,line width=0.6pt] (2.72,2.60) -- (4.48,2.60);
  \node[font=\fontsize{6.2pt}{7pt}\selectfont,text=bktink] at (3.60,2.60) {\(2L \times 2L\)};

  \node[font=\fontsize{5.4pt}{6.9pt}\selectfont,text=subgray,align=left,anchor=north west] at (0.22,3.76)
    {\(P_L = r_{L,L}\,r_{L,2L}\)\\
     For \(D_L \le d \le \frac{1}{4}\):\\
     \((1-d)^2 P_L\)\\
     \(\;\ge [2(1-d)^2-1]^2\)};

  \draw[subgray!30,line width=0.45pt] (0.24,1.60) -- (4.80,1.60);
  \node[font=\fontsize{5.4pt}{7.5pt}\selectfont,text=subgray,align=left,anchor=north west] at (0.22,1.52)
    {\textbf{\textcolor{bktink}{All \(L\):}} \(P_L U_{2L} \le U_L\);\;\(\mu=0 \Rightarrow U_L > \frac{2}{25}\)\\
     \textbf{\textcolor{hotink}{Even \(L\):}} \(P_L D_{2L} \le D_L^2\)\\
     \(D_L \le \alpha \implies D_{2L}/\alpha \le (D_L/\alpha)^2\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (0.10,0.25) rectangle (4.95,5.55);

\node[anchor=south west,font=\fontsize{7.4pt}{8.5pt}\selectfont\bfseries,text=linknavy,inner sep=0pt]
  at (5.35,5.66) {(b) Two cuts \& shell Ward};

\begin{scope}
  \clip (5.35,0.25) rectangle (10.35,5.55);
  \fill[white] (5.35,0.25) rectangle (10.35,5.55);

  \draw[subgray!65,line width=0.7pt] (5.65,1.82) rectangle (10.05,5.15);

  \draw[hotink,line width=1.15pt,densely dashed] (5.92,1.82) -- (5.92,5.15);
  \draw[hotink,line width=1.15pt,densely dashed] (8.52,1.82) -- (8.52,5.15);
  \node[font=\fontsize{5.4pt}{6pt}\selectfont,text=hotink,anchor=south] at (5.92,5.17) {cut 1};
  \node[font=\fontsize{5.4pt}{6pt}\selectfont,text=hotink,anchor=south] at (8.52,5.17) {cut 2};
  \draw[hotink!75,<->,line width=0.55pt] (5.96,4.90) -- (8.48,4.90);
  \node[font=\fontsize{5.4pt}{6pt}\selectfont,text=hotink,fill=white,inner sep=0.8pt] at (7.22,4.90) {\(\approx L/2\)};

  \coordinate (orig) at (7.05,3.34);
  \fill[bktfill,fill opacity=0.78] (6.32,2.61) rectangle (7.78,4.07);
  \fill[white] (6.54,2.83) rectangle (7.56,3.85);
  \draw[bktink,line width=0.8pt] (6.32,2.61) rectangle (7.78,4.07);
  \draw[bktink!65,densely dashed,line width=0.6pt] (6.54,2.83) rectangle (7.56,3.85);
  \fill[linknavy] (orig) circle (1.8pt);
  \node[font=\fontsize{5.7pt}{6pt}\selectfont,text=linknavy,below right=0.5pt] at (orig) {\(0\)};

  \fill[bktink] (7.78,3.92) circle (1.9pt);
  \node[font=\fontsize{5.5pt}{6pt}\selectfont,text=bktink,fill=white,fill opacity=0.90,text opacity=1,
        inner sep=0.8pt,anchor=south west] at (7.80,3.96) {\((u,y)\)};
  \fill[dichink] (8.52,3.34) circle (1.9pt);
  \node[font=\fontsize{5.5pt}{6pt}\selectfont,text=dichink,fill=white,fill opacity=0.90,text opacity=1,
        inner sep=0.8pt,anchor=west] at (8.60,3.34) {\((2u,0)\)};
  \draw[dichink,->,line width=0.65pt] (7.05,3.34) -- (7.74,3.88);
  \draw[dichink,->,line width=0.65pt,densely dashed] (7.81,3.88) -- (8.48,3.37);

  \node[font=\fontsize{5.4pt}{6pt}\selectfont,text=bktink,fill=white,fill opacity=0.92,text opacity=1,
        inner sep=1.2pt,rounded corners=1pt] at (7.08,2.24) {shell \(k \le R \le k+1\)};

  \draw[subgray!30,line width=0.45pt] (5.50,1.60) -- (10.20,1.60);
  \node[font=\fontsize{5.7pt}{7.6pt}\selectfont,text=subgray,align=left,anchor=north west] at (5.50,1.52)
    {\(U_L \ge 2/25 \implies\) shell hit \(c_1(k+1)^{-2}\)\\
     Reflection chain \(\implies c_2(1+d)^{-4}\) (axis)\\
     Two axes \(\implies G_L(x) \ge c_3(1+R)^{-8}\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (5.35,0.25) rectangle (10.35,5.55);

\node[anchor=south west,font=\fontsize{7.4pt}{8.5pt}\selectfont\bfseries,text=linknavy,inner sep=0pt]
  at (10.75,5.66) {(c) Short slab \& current repair};

\begin{scope}
  \clip (10.75,0.25) rectangle (15.75,5.55);
  \fill[white] (10.75,0.25) rectangle (15.75,5.55);

  \fill[neutralfill] (11.24,4.24) rectangle (15.48,5.26);
  \fill[slabfill] (11.24,3.36) rectangle (15.48,4.24);
  \draw[subgray!75,line width=0.7pt] (11.24,3.36) rectangle (15.48,5.26);
  \draw[slabink,line width=0.95pt] (11.24,4.24) -- (15.48,4.24);

  \node[font=\fontsize{5.5pt}{6.6pt}\selectfont,text=subgray,align=center] at (13.36,4.75)
    {Exterior \(c = \beta J - a\)\\(fixed winding \(W_{\mathrm{ext}}\))};
  \node[font=\fontsize{5.5pt}{6.6pt}\selectfont,text=slabink,align=center] at (13.36,3.80)
    {\textbf{Short slab \(a\)}: integer\\currents \& height shift};

  \draw[subgray!75,line width=0.55pt] (11.14,3.36) -- (11.06,3.36) -- (11.06,5.26) -- (11.14,5.26);
  \node[rotate=90,font=\fontsize{5.5pt}{6pt}\selectfont,text=subgray] at (10.94,4.31) {\(\beta J\)};

  \draw[bktink!55,fill=bktfill,line width=0.65pt] (11.28,1.98) rectangle (12.50,3.12);
  \draw[hotink,fill=hotfill,line width=0.7pt] (11.71,2.37) rectangle (12.07,2.73);
  \fill[hotink] (11.89,2.55) circle (1.5pt);
  \node[font=\fontsize{5.3pt}{6pt}\selectfont,text=bktink] at (11.89,1.80) {repair annulus};

  \node[draw=slabink!60,fill=slabfill!65,rounded corners=1.5pt,inner sep=2.2pt,
        font=\fontsize{5.5pt}{7.0pt}\selectfont,text=slabink,align=left,anchor=west]
    at (12.74,2.54)
    {Sparse loss (\(S \ge 196\)):\\
     \(25.5 \times 10^{-6}\) per site\\
     \(< 26 \times 10^{-6}\) budget};

  \draw[subgray!30,line width=0.45pt] (10.90,1.60) -- (15.60,1.60);
  \node[font=\fontsize{5.7pt}{7.6pt}\selectfont,text=subgray,align=left,anchor=north west] at (10.90,1.52)
    {\(\exists \delta > 0:\; U_{L,0} \ge \delta\) on even \(L_k \to \infty\)\\
     \(\implies \mu = 0\) by Dichotomy (Thm.~\ref{thm:dichotomy})\\
     \(\implies\) full algebraic phase, all \(L \ge 4\)};
\end{scope}
\draw[subgray!70,line width=0.65pt] (10.75,0.25) rectangle (15.75,5.55);
\end{tikzpicture}
\caption{Geometric proof mechanisms. (a) Two-sheeted cover doubling \(L\times L \to 2L\times L \to 2L\times 2L\) with compensation product \(P_L = r_{L,L}\,r_{L,2L}\), yielding both the all-period curvature bound \(P_L U_{2L} \le U_L\) and the sharp even-period quadratic recursion \(P_L D_{2L} \le D_L^2\). (b) Two separated seam cuts convert \(U_L \ge 2/25\) into a long-range correlation lower bound; iterating the shell Ward identity forces a \((k+1)^{-2}\) hit on every admissible shell, which reflection chaining turns into \((1+R)^{-8}\). (c) Slicing a short imaginary-time slab \(a\) out of \(\beta J = a + c\) and repairing height gradients around sparse defects certifies a uniform winding floor along even tori, which the dichotomy upgrades to the complete algebraic phase.}
\label{fig:mechanisms}
\end{figure}

\subsection{Spatial doubling}\label{subsec:doublings}

For any square period \(L \ge 4\), define the simultaneous doubling ratio (\code{RatioProduct})
\begin{equation}\label{eq:PL-def}
  P_L = r(L, L)\, r(L, 2L) = \frac{Z_{2L,L}}{Z_{L,L}^2}\cdot\frac{Z_{2L,2L}}{Z_{2L,L}^2}.
\end{equation}
Notice that \(Z_{2L,L}\) appears in the numerator of the first factor and the denominator of the second. This cancellation enforces a tight lower bound on \(P_L\):

\begin{lemma}[Ratio compensation; \code{doubleRatio_lower}]\label{lem:compensation}
If \(D_L := D_{L,0} \le d \le 1/4\), then
\begin{equation}\label{eq:PL-lower}
  (1 - d)^2 P_L \ge \bigl(2(1 - d)^2 - 1\bigr)^2.
\end{equation}
In particular, \(D_L \le \alpha\) implies \(P_L \ge \alpha\), and \(D_L \le 2/25\) implies \(P_L \ge 1/2\).
\end{lemma}

\begin{proof}
Set \(a = (1-d)^2 \ge 9/16 > 1/2\), \(q = r(L,L)\), \(q' = r(L,2L)\), and \(y = D^y(2L, L)\). By~\eqref{eq:rect-ratio} and rotational symmetry of the square torus, \(q \ge (1 - D_L)^2 \ge a\) and \(q' \ge (1 - y)^2\). Setting \((u, v) = (0, \pi/2)\) in~\eqref{eq:rect-loss} yields \(q y \le 1 - (1 - D_L)^2 \le 1 - a\). Hence \(q(1 - y) \ge q + a - 1 \ge 0\), so \(q^2 q' \ge (q + a - 1)^2\), and multiplying by \(a\) gives
\[
  a q(q q') - (2a - 1)^2 q \ge (q - a)\bigl(a q - (1 - a)^2\bigr) \ge 0,
\]
since \(q \ge a > 1/2\) implies \(a q \ge a^2 > (1 - a)^2\). Dividing by \(q > 0\) proves~\eqref{eq:PL-lower}. For \(d = \alpha\),~\eqref{eq:alpha-eq} gives \(P_L \ge \alpha\); for \(d = 2/25\), direct arithmetic gives \([2(23/25)^2 - 1]^2/(23/25)^2 = 187489/330625 > 1/2\).
\end{proof}

Uniqueness of \(\alpha\) in \((7/40, 9/50)\) follows from the monotonicity of \([2(1-b)^2 - 1]^2 / (1-b)^2\) on \(b \in (0, 1 - 1/\sqrt{2})\) (\code{Threshold}). The ratio \(P_L\) enters two distinct doubling inequalities:

\begin{enumerate}
  \item \emph{All-period curvature doubling (\code{Stiffness}).} Applying~\eqref{eq:rect-loss} first horizontally \((u, 0) \mapsto (2u, 0)\) and then vertically \((0, 2u) \mapsto (0, 2u)\) (after axis swap) yields
  \[
    P_L\left(1 - \frac{Z_{2L,2L}(2u, 0)}{Z_{2L,2L}}\right)
    \le 4\left(1 - \frac{Z_{L,L}(u, 0)}{Z_{L,L}}\right)
    \qquad (\forall u \in \R).
  \]
  Dividing by \(u^2\) and sending \(u \to 0\) cancels the factor \(4 = 2^2\) and yields, for \emph{every} \(L \ge 4\) (even or odd),
  \begin{equation}\label{eq:U-doubling}
    P_L\, U_{2L,i} \le U_{L,i}.
  \end{equation}
  Immediate consequence: if \(\mu = 0\), then \(D_{2L,i} \ge \alpha\) (because \(2L\) is even), so \(U_{2L,i} \ge D_{2L,i} \ge \alpha\). If \(U_{L,i} \le 2/25\), then \(D_{L,i} \le 2/25\), so Lemma~\ref{lem:compensation} gives \(P_L \ge 1/2\), whence \(U_{L,i} \ge P_L U_{2L,i} \ge \alpha/2 > 7/80 > 2/25\), a contradiction. Thus \(\mu = 0\) forces \(U_{L,i} > 2/25\) for every \(L \ge 4\) (even and odd) and \(U_{L,i} \ge \alpha\) for every even \(L \ge 4\), proving~\eqref{eq:stiff-floors}.
  \item \emph{Sharp even-period quarter-twist doubling (\code{Sector}, \code{Doubling}).} For an \emph{even} period \(L\), slicing the imaginary-time path integral spatially along the horizontal direction produces a finite-time transfer matrix \(T\) that commutes with the conserved net horizontal flux \(r \in \Z\) across a vertical cut (\code{Contraction}, \code{TransferStar}). Because \(L\) is even, the diagonal sector weights \(w_L(r) = \sum_{j:\,\mathrm{flow}(j)=r} (T^L)_{jj}\) are nonnegative and obey \(w_L(-r) = w_L(r)\) and \(w_{2L}(r) \le \sum_{j:\,\mathrm{flow}(j)=r} (T^L)_{jj}\, w_L(r)\). Weighting by \(1 - \cos(\pi r / 2)\) and using \(2 w_L(r) \le \sum_{s \neq 0} (1 - \cos(\pi s/2)) w_L(s)\) for every \(r\) with \(\cos(\pi r/2) \neq 1\) gives \(2 r(L, L) D^x(2L, L) \le D^x(L, L)^2\) in the continuous-time limit. Combining with \(r(L, 2L) D^x(2L, 2L) \le 2 D^x(2L, L)\) from~\eqref{eq:rect-loss} yields, for every even \(L \ge 4\),
  \begin{equation}\label{eq:D-doubling}
    P_L\, D_{2L,i} \le D_{L,i}^2.
  \end{equation}
  Whenever \(D_{L,i} \le \alpha\), Lemma~\ref{lem:compensation} gives \(P_L \ge \alpha\), and hence the self-sustaining quadratic contraction
  \begin{equation}\label{eq:alpha-contraction}
    \frac{D_{2L,i}}{\alpha} \le \left(\frac{D_{L,i}}{\alpha}\right)^2.
  \end{equation}
\end{enumerate}

\subsection{The massive phase}\label{subsec:massive}

As a classical precedent for controlling correlations via boundary twists, Kanazawa's extension of the Tomboulis--Yaffe inequality~\cite[Theorem~5]{kanazawa2009} relies on a group average of twisted partition functions; here a single quarter-turn deficit on one even square suffices, because the quadratic contraction~\eqref{eq:alpha-contraction} automatically propagates its smallness to larger squares.

Suppose \(\mu > 0\) and fix \(0 < r < \mu\). By definition~\eqref{eq:mass-def}, there exists an even period \(N \ge 4\) and \(r' \in (r, \mu)\) such that \(D_{N,i} < \alpha \ee^{-r' N}\). Iterating~\eqref{eq:alpha-contraction} preserves the rate \(r'\) along dyadic multiples \(2^j N\) (\code{Dyadic}). To transfer quarter-twist decay to \emph{all} nonzero flux sectors (including multiples of \(4\), where \(1 - \cos(\pi q/2) = 0\)), consider the spatial transfer matrix \(T\) of an even column of width \(N\) and height \(L\), with \(B = \Tr(T^N)\) and \(B_{\neq 0} = \sum_{q \neq 0} w_N(q)\); the sector pairing bound (\code{Sector}, \code{Restricted}) gives
\[
  B_{\neq 0} B \le 2\bigl(B^2 - \Tr(T^{2N})\bigr),
  \qquad
  \limsup_{\text{time grid}} \frac{B_{\neq 0}}{B}
  \le 2\bigl(1 - r(N, L)\bigr) \le 4 D^x(N, L)
\]
via~\eqref{eq:rect-ratio}, so \(4 D^x(N, L) < \ee^{-r N}\) suppresses all nonzero flux sectors uniformly (\code{Scale}). Interpolating between even short columns of width \(2^j N\) and arbitrary target side lengths \(L \ge 4\) (even or odd) transfers this exponential decay to all sufficiently large \(L\) (\code{Interpolate}, \code{Scale}):
\begin{itemize}
  \item For \(G_L(x)\) with \(x \neq 0\), inserting \(S_0^+ S_x^-\) shifts the net flux along an axis realizing \(R(x)\) across the two complementary intervals of the torus separating \(0\) and \(x\) by \(1\), so at least one of the two intervals carries a nonzero flux sector (\code{CutFlow}, \code{PairDecay}), giving \(G_L(x) \le C_1 \ee^{-r R(x)}\).
  \item For \(U_{L,i}\), the same interpolation bounds the small-angle twist deficit \(1 - Z_{L,i}(\pi/M)/Z_L\) at cutoff \(M = 2 r L\) (\code{AngleDecay}). Using the elementary bound
  \[
    x^2 - M^2\!\left(1 - \cos\frac{\pi x}{M}\right) \le 16\,\ee^{-M/2}\,\ee^{\abs{x}} \qquad (\forall x \in \R,\; M > 0)
  \]
  together with a real-tilt control of \(\E[\ee^{\abs{W_i}}]\) (\code{MomentBound}, \code{CurvatureDecay}) gives \(U_{L,i} \le C_2 L^2 \ee^{-r L}\) for all large \(L\).
\end{itemize}
Absorbing the finitely many remaining small periods into the constant \(C\) proves~\eqref{eq:exp-pred} for every \(0 < r < \mu\), and hence \(U_{L,i} \to 0\) (\code{Massive}).

To obtain the exact even-period rates~\eqref{eq:exact-rates} (\code{Rate}), observe that for every even \(L = 2k + 4\), the definition of \(\mu\) directly implies the lower bound
\[
  \alpha \ee^{-\mu L} \le D_{L,i} \le U_{L,i},
\]
so \(\limsup_{L\text{ even}} (-\log U_{L,i})/L \le \limsup_{L\text{ even}} (-\log D_{L,i})/L \le \mu\). Conversely, for any \(r < \mu\) (if \(\mu = 0\), using the volume-uniform bound \(U_{L,i} \le C_0\); if \(\mu > 0\), taking \(s \in (r, \mu)\) and \(U_{L,i} \le C_s L^2 \ee^{-s L}\)), eventually \(D_{L,i} \le U_{L,i} < \ee^{-r L}\), giving \(\liminf_{L\text{ even}} (-\log D_{L,i})/L \ge \liminf_{L\text{ even}} (-\log U_{L,i})/L \ge \mu\). Finally, for fixed \((S, J, i)\), \(\mu(S,J,\beta) > 0\) holds iff \(\exists k\) with \(D_{2k+4,i}(\beta) < \alpha\); since each finite-box function \(\beta \mapsto D_{2k+4,i}(\beta)\) is continuous, the union of open preimages \(\{\beta > 0 : \mu > 0\}\) is open (\code{Open}). Because the square torus is rotationally symmetric, \(D_{L,0} = D_{L,1}\), so \(\mu_0 = \mu_1\). This completes the proof of Theorem~\ref{thm:mass}.

\subsection{Shell Ward propagation}\label{subsec:ward-lower}

It remains to show that when \(\mu = 0\) (so \(U_{L,i} > 2/25\) for all \(L \ge 4\)), equal-time correlations obey the uniform polynomial lower bound \(G_L(x) \ge c(1+R(x))^{-8}\) (\code{FourPoint}--\code{Massless}). Whereas in the classical Villain model Aizenman, Harel, Peled, and Shapiro~\cite[Theorem~1.4 and Section~10.3]{ahps2021} derived a shell-sum correlation lower bound from delocalization of the dual height field (and discussed its extension to planar XY), here our shell estimate is driven directly by the positive quantum twist curvature on the torus.

Set \(K = \sum_{a \in \vec E_L} T_a = -H_L / J\), so that \(\ee^{-\beta H_L} = \ee^{c K}\) with \(c = \beta J\), and work in the real planar matrix coordinates of \code{Cartesian} and \code{Current}:
\[
  X_x = S_x^+ + S_x^- = 2 S_x^x, \qquad
  Y_x = S_x^+ - S_x^- = 2\ii S_x^y, \qquad
  C_{xy} = S_x^+ S_y^- - S_y^+ S_x^-.
\]
For \(r, s \ge 0\) with \(r + s = c\), define the normalized two-time correlation \(\widehat\Gamma_{r,s}(x, y) = \Tr(\ee^{r K} X_x \ee^{s K} X_y)/Z_L\); by \(U(1)\) symmetry and zero-field spin reversal, \(G_L(x) = \frac{1}{2}\widehat\Gamma_{0,c}(0, x)\) (\code{EqualG}). The two-replica sign inequalities from Section~\ref{subsec:double-cover} imply a two-time Ginibre-type bound (\code{Ginibre}, \code{FourPoint}): whenever all four cross-pair two-time correlations \(\widehat\Gamma_{r,s}(x,z), \widehat\Gamma_{r,s}(x,w), \widehat\Gamma_{r,s}(y,z), \widehat\Gamma_{r,s}(y,w)\) are bounded by \(M\), the normalized two-time current correlation satisfies
\begin{equation}\label{eq:two-currents}
  \abs{\Tr(\ee^{r K} C_{xy} \ee^{s K} C_{zw})} \le M^2 Z_L.
\end{equation}
Moreover, two-time correlations are bounded by equal-time correlations up to a spin- and coupling-dependent factor \(K_t(S, c) > 0\): \(\widehat\Gamma_{r,s}(x, y) \le K_t\,\widehat\Gamma_{0,c}(x, y)\) (\code{TimeCompare}).

The algebraic lower bound proceeds in three steps:
\begin{enumerate}
  \item \emph{Two separated cuts (\code{TwoCuts}, \code{TiltCurve}, \code{Far}).} For the real seam tilt \(c\sum_a \ee^{t\,\mathrm{cross}_0(a)} T_a\) across \(x_0 = L - 1\), before differentiating a second time we commute the total spin charge on the strip \(\{0 \le x_0 \le k\}\) to move the first current insertion to the parallel cut at \(x_0 = k = a_L := \lfloor L/2 \rfloor - 1\). The resulting two-cut Duhamel response has no contact term (the cuts have disjoint supports separated by distance \(a_L\); \code{Across}) and bounds \(U_{L,0} Z_L\) from above. Applying~\eqref{eq:two-currents} to all \(L^2\) bond pairs between the two cuts shows that if \(\widehat\Gamma_{0,c}(0, x) \le M\) for all \(R(x) \ge a_L\), then
  \begin{equation}\label{eq:far-stiff}
    U_{L,0} \le \bigl(c L K_t M\bigr)^2.
  \end{equation}
  Since \(U_{L,0} \ge 2/25 > 1/16\), this enforces \(c K_t L M \ge 1/4\).
  \item \emph{Concentric shell Ward iteration (\code{Response}, \code{ShellWard}, \code{Propagate}, \code{ShellHit}).} For any site potential \(\phi : \Lambda_L \to \R\) with \(\phi(0) = 1\) and \(\phi(y) = 0\), the Duhamel commutator identity for a local spin rotation generated by \(\sum_x \phi(x) S_x^z\) reads
  \[
    \mathrm{Resp}_c\bigl(\mathcal F(\nabla\phi),\, X_y Y_0\bigr) = -\widehat\Gamma_{0,c}(0, y)\,Z_L,
  \]
  where \(\mathcal F(\nabla\phi) = c\sum_{e\in E_L} (\nabla_e\phi)\,C_{\mathrm{tip}(e),\mathrm{base}(e)}\). Choosing \(\phi = \mathbf 1_{\{R(x) \le k\}}\), the support of \(\nabla\phi\) consists of at most \(16(k+1)\) bonds whose endpoints lie in the shell \(k \le R(z) \le k + 1\). Applying the mixed current--spin version of~\eqref{eq:two-currents} on each boundary bond proves the propagation step: if \(\widehat\Gamma_{0,c}(0, z) \le B\) on the shell \(k \le R(z) \le k + 1\) and \(\widehat\Gamma_{0,c}(0, w) \le M\) for all \(R(w) \ge a\), then
  \[
    \widehat\Gamma_{0,c}(0, y) \le 16 c K_t^2 (k + 1) B M \qquad \bigl(\forall y \text{ with } R(y) \ge a + k + 1\bigr).
  \]
  Let \(A_{\mathrm{sh}} = \max\{1, 2A^2, c K_t, 16 c K_t^2\}\) and \(c_{\mathrm{sh}} = (64 A_{\mathrm{sh}}^3)^{-1}\). If \(B \le c_{\mathrm{sh}}/(k+1)^2\), then each shell crossing multiplies the exterior ceiling by a factor \(f = A_{\mathrm{sh}}(k+1)B \le 1/2\); iterating \(j = \lfloor a_L/(k+1)\rfloor\) times yields \((j+1) A_{\mathrm{sh}}(k+1) M \le 1/32\), contradicting \(c K_t L M \ge 1/4\) since \(L \le 4(j+1)(k+1)\). Consequently, every admissible shell \(k + 1 \le a_L\) contains a witness \(x\) with \(k \le R(x) \le k + 1\) and \(\widehat\Gamma_{0,c}(0, x) > c_{\mathrm{sh}}/(k+1)^2\).
  \item \emph{Reflection chaining to all lattice sites (\code{Axis}, \code{Massless}).} By lattice symmetry, the shell witness can be placed at \((u, y)\) with \(k \le u \le k + 1\). Applying the correlation-chaining inequality \(\widehat\Gamma_{0,c}(x, z) \ge \widehat\Gamma_{0,c}(x, y)\widehat\Gamma_{0,c}(y, z) / (4 A^2)\) (obtained from two-replica positivity; \code{Join}) to the witness \((u, y)\) and its reflection \((u, -y)\) places a witness on the horizontal axis at \((2u, 0)\) of height \(\ge c_{\mathrm{sh}}^2 / [4A^2(k+1)^4]\). Adjusting the axial distance by at most \(2\) lattice steps via a fixed short-distance floor yields an axial lower bound \(\widehat\Gamma_{0,c}(0, (d, 0)) \ge c_{\mathrm{ax}}(1 + d)^{-4}\) for all \(2d \le L\). Finally, chaining one horizontal step \((0, 0) \to (x_0, 0)\) and one vertical step \((x_0, 0) \to (x_0, x_1)\) gives
  \[
    G_L(x) = \frac{1}{2}\widehat\Gamma_{0,c}(0, x) \ge \frac{c_{\mathrm{ax}}^2}{8 A^2}\,\frac{1}{(1 + R(x))^8}
  \]
  for every \(x \in \Lambda_L\) and every \(L \ge 4\), with a strictly positive constant \(c_{\mathrm{low}} = c_{\mathrm{ax}}^2/(8 A^2)\) depending only on \((S, \beta J)\).
\end{enumerate}

Combining \(\mu \ge 0\), the massive-phase characterization for \(\mu > 0\), the algebraic lower bound and stiffness floor~\eqref{eq:stiff-floors} for \(\mu = 0\), and Theorem~\ref{thm:power-law} establishes Theorem~\ref{thm:dichotomy}.

\section{Low-Temperature Quantum XY Phase}\label{sec:low-spin}

Theorem~\ref{thm:dichotomy} provides a decisive reduction for proving the existence of the low-temperature algebraic phase at fixed \((S, J, \beta)\): if there exists a constant \(\delta > 0\) such that \(U_{L,0} \ge \delta\) along an unbounded sequence of periods \(L\) (even along a single axis, and with \(\delta\) arbitrarily smaller than \(2/25\)), then \(\lim_{L\to\infty} U_{L,0} = 0\) fails, forcing \(\mu = 0\) and thereby recovering the \emph{complete} algebraic phase (both axes, all odd and even periods \(L \ge 4\), \(U_{L,i} > 2/25\), and \(c(1+R)^{-8} \le G_L(x) \le C(1+R)^{-\eta}\)). In this section we describe how this winding floor is established on the three low-temperature half-lines of Theorem~\ref{thm:bkt-transition}, culminating in the fixed-spin BKT transition for every \(S \ge 196\).

\subsection{Short-time slab currents}\label{subsec:slab}

Multiscale decompositions and spatially varying shifts also appear in the classical Coulomb-gas method of Fr\"ohlich and Spencer~\cite{fs1981}, as developed for the integer-valued Gaussian field and Villain model by Kharash and Peled~\cite{kp2017}. Here the shift must preserve the occupations at the two ends of a time interval and control the cost for each possible exterior winding.

With \(K = \sum_{a \in \vec E_L} T_a = -H_L / J\), split the dimensionless inverse temperature as \(\beta J = a + c\) with a short imaginary-time slab of duration \(a > 0\) and an exterior interval \(c = \beta J - a > 0\), so that \(\ee^{-\beta H_L} = \ee^{a K}\ee^{c K}\). Conditioning on both the boundary configurations \((\sigma, \tau)\) and the exterior hopping word \(w_{\mathrm{ext}}\) contributing to \(\langle \tau \mid \ee^{c K} \mid \sigma \rangle\) fixes the exterior winding \(W_{\mathrm{ext}} = W_0(w_{\mathrm{ext}})\), while expanding the slab matrix element \(\langle \sigma \mid \ee^{a K} \mid \tau \rangle\) via timed hopping trajectories (obtained as the limit of discrete time grids) decomposes the total winding number as \(W_0 = W_{\mathrm{slab}} + W_{\mathrm{ext}}\) (\code{ClockLimit}, \code{Exterior}, \code{TotalWind}, \code{TimeSlab}). Within the slab, the directed hop counts \((N_e^+ , N_e^-)\) on each undirected bond define an integer current \(I_e = N_e^+ - N_e^- \in \Z\) whose outward lattice divergence is fixed solely by the boundary configurations \((\sigma, \tau)\):
\[
  (\mathrm{div}\,I)_x = \tau(x) - \sigma(x) \qquad (\forall x \in \Lambda_L).
\]
Adding the lattice curl of a lifted dual height function \(h\) (with unit vertical increment \(h(u + L e_1) = h(u) + 1\) for a unit winding shift) changes \(I\) without altering \(\mathrm{div}\,I\) (\code{Release}, \code{PhaseGame}). If a single unit of total winding can be shifted inside the slab at a strictly positive cost factor, then regardless of the arbitrary integer exterior winding \(W_{\mathrm{ext}}\), at least one of the unshifted or shifted slab currents yields \(W_{\mathrm{slab}} + W_{\mathrm{ext}} \neq 0\), giving a uniform lower bound \(\mathbb P(W_0 \neq 0) \ge \delta > 0\) and hence \(U_{L,0} = \E[W_0^2] \ge \delta\).

Two quantum obstructions complicate this classical-style height shift:
\begin{enumerate}
  \item \emph{Occupation-dependent amplitudes.} A site with large \(\abs{S_x^z}\) has suppressed raising/lowering matrix elements \(\sqrt{A^2 - (S_x^z \pm \half)^2}\), and heavy traffic on a bond distorts the Poisson-like hop statistics.
  \item \emph{Dependent defect regions.} Sites where the local amplitude or hop-count statistics deviate from the near-equatorial baseline (``defects'') are not independent across the lattice.
\end{enumerate}

We overcome both obstructions via a two-layer architecture (\code{LocalRepair}--\code{SquareWin}):
\begin{itemize}
  \item \emph{Multiscale height repair around sparse defects.} On an even torus, any height shift must remain flat on the defective bonds. Starting from a linear harmonic ramp giving unit total winding, we apply local linear Dirichlet repairs on concentric square annuli around defective regions, preserving exterior boundary values while controlling the slope and quadratic Dirichlet energy (\code{LocalRepair}, \code{LocalOperator}). Nearby defects are iteratively clustered to their midpoints and promoted to larger scales (\code{Multiscale}); the first eighteen scales are tracked explicitly (\code{SquareRows1}--\code{SquareRows6}), and all higher scales are closed by induction (\code{TailCap}, \code{TailStage}).
  \item \emph{Checkerboard reduction to independent sets.} Using the checkerboard decomposition of an even torus and dimer matching (\code{Checkerboard}, \code{DimerMatch}, \code{CoverPrize}), the probability of an arbitrary (possibly adjacent) defect configuration is dominated by products over \emph{independent sets} \(I \subset \Lambda_L\) (no two sites in \(I\) are nearest neighbors). Thus it suffices to establish a geometric sparse-loss bound of the form
  \begin{equation}\label{eq:sparse-goal}
    \E\!\left[\prod_{x \in I} L_x(\sigma, \tau, w)\right] \le p^{\abs{I}}
    \qquad (\forall\text{ independent } I \subset \Lambda_L)
  \end{equation}
  for a local loss weight \(L_x \in [0, 1]\) and a rate \(p\) strictly below the multiscale survival threshold \(p_{\mathrm{crit}}\). Crucially,~\eqref{eq:sparse-goal} is a simultaneous product estimate over arbitrary independent sets and never assumes independence between sites.
\end{itemize}

\subsection{Low-temperature rays}\label{subsec:three-rays}

Three progressively sharper implementations of the sparse-loss scheme~\eqref{eq:sparse-goal} are formalized in Lean, yielding all regimes of Theorem~\ref{thm:bkt-transition}:

\paragraph{1. Existential large-spin ray (\code{Low}, \code{Transition}).}
Using a basic polar pressure comparison on the exterior slab (\code{PolarRatio}) together with a coarse multiscale winding comparison along the dyadic sequence \(L_k = 2^{30 + 13k}\), \code{Ray.cold_sample} establishes \(U_{L_k, 0} \ge 1/4\), with \code{Ray.concrete_large} (\code{DyadicSpin}) supplying the explicit condition \(S \ge 2^{6492}\); the resulting cold ray yields \code{Ray.large_spin} and \code{fixed_transition}, closing the existential clause of \code{bkt_transition}.

\paragraph{2. Spin \(S \ge 500\) (\(\beta J \ge 8/5\)) and \(S \ge 700\) (\(\beta J \ge 1\)) (\code{MarkedRay}, \code{Settle}).}
Here the short slab has duration \(a = 12/A^2 \le 1/1000\) (so \(c = \beta J - a \ge 999 a\)), paired with a two-width discrete Gaussian mixture (\code{TwoWidths}, \(0 \le j \le 48\) in ten groups), endpoint marking across five magnetization cells (\code{MeterCell1}--\code{MeterCell5}), and an independent-set thermal magnetization bound (\code{ColdMeter}, \code{MiddleMeter}). Summing over the marked streams yields a positive winding floor along cofinal even boxes for every \(S \ge 500, \beta J \ge 8/5\) and every \(S \ge 700, \beta J \ge 1\).

\paragraph{3. Spin \(S \ge 196\) (\(\beta J \ge 13\)) (\code{Spin196}).}
To reach \(S = 196\) (\(A = 393/2\)) and every larger spin with \(\beta J \ge 13\), we shorten the slab to \(a = 6.1 / A^2 \le 1/1000\) (retaining \(c = \beta J - a \ge 999 a\)) and sharpen both sides of the comparison between the multiscale budget and the sparse local loss:

\begin{itemize}
  \item \emph{Independent-set magnetization sensor (\code{TiltBound}, \code{ThresholdMeter}).} At each site \(x\), set \(z_x = (S_x^z)^2 / A\) and define the truncated sensor
  \begin{equation}\label{eq:sensor}
    s(z) = \min\bigl\{0.95\, z - 1.1 - \log(1 + 0.6\, z),\, 41\bigr\}.
  \end{equation}
  Using two-time trace convexity and a variational pressure comparison against an equatorial coherent trial state, we prove that for every independent set \(I \subset \Lambda_L\) and every \(S \ge 196, \beta J \ge 13\),
  \begin{equation}\label{eq:indep-sensor}
    \frac{1}{Z_L}\sum_{\sigma} \exp\!\left(\sum_{x \in I} s\bigl((S_x^z(\sigma))^2 / A\bigr)\right) \langle\sigma \mid \ee^{-\beta H_L} \mid \sigma\rangle \le 1.
  \end{equation}
  Combining~\eqref{eq:indep-sensor} with exponential tilting of the eight directed arc counts incident to each site in \(I\) controls both endpoint magnetization deviations and hop-count tails simultaneously (\code{GaugePair}, \code{Tariff}).
  \item \emph{Seventeen-interval degree-by-degree positive inversion (\code{DegreeStep}, \code{CompleteRange}).} Inside the normal magnetization window where the normalized midpoint satisfies \(\abs{c_{\mathrm{mid}}} \le 31/100\) and step size \(h \le 1/393\), averaging pair deletions across temporal positions (\code{AverageRemoval}) and expanding the log-amplitude around the midpoint (\code{OrderedBox}, \code{MomentWindow}) yields a degree-by-degree positivity test for selecting nonnegatively weighted current updates satisfying both sign constraints. We partition \([0, 0.31]\) into \(17\) closed intervals (Table~\ref{tab:intervals}), each verified by an exact integer-encoded finite rational certificate in Lean (\code{DegreeGrid1}--\code{DegreeGrid17}), extended to all higher degrees by explicit tail induction (\code{BookExcess}, \code{FullCover}).
  \item \emph{Sixty-term discrete Gaussian mixture and margin \(25.5 < 26\) (\code{FilmWin}, \code{SparseCost}, \code{FrameLimit}).} On the survival side, the single-bond current profile is built from a symmetric \(60\)-term positive Gaussian mixture (\code{FilmNodes}, \code{FilmList}) certified over \(128\) real tilt intervals (\code{FilmIntervals}, \code{FilmChord}, \code{FilmOutside}) and all integer currents (\code{FilmCounts}, \code{FilmInfinite}). From the multiscale starting allowance \(46 \times 10^{-6}\) (\code{StarterBook}), subtracting the mixture price \(20 \times 10^{-6}\) (\code{FilmPrice}) leaves a strict survival budget of \(p_{\mathrm{crit}} = 26 \times 10^{-6}\) (\code{FilmWin}). On the loss side, allocating the tariff across the eight oriented arcs and endpoint events (\code{StarTariff}, \code{SparseCost}) proves~\eqref{eq:sparse-goal} with
  \begin{equation}\label{eq:margin-196}
    p = 25.5 \times 10^{-6} < 26 \times 10^{-6} = p_{\mathrm{crit}}.
  \end{equation}
  This strict gap of \(0.5 \times 10^{-6}\) survives the discrete time-grid limit (\code{FrameLimit}), yielding
  \begin{equation}\label{eq:winding-196}
    U_{L,0} \ge \frac{1}{4}\,\ee^{-18 \times 0.58} > 0
  \end{equation}
  for every sufficiently large even period \(L = 2N + 4\) (\code{cofinal_winding}). By Theorem~\ref{thm:dichotomy}, \(\mu = 0\) and the entire algebraic phase follows for every \(L \ge 4\) and both axes.
\end{itemize}

\begin{table}[htbp]
\centering\footnotesize
\caption{The \(17\) closed intervals partitioning \(10^5\abs{c_{\mathrm{mid}}} \in [0, 31000]\) certified in \code{DegreeGrid1}--\code{DegreeGrid17} for the \(S \ge 196\) degree-by-degree positive inversion. Every interval is verified inside the Lean kernel from exact integer tables by \code{decide +kernel}, with \code{Book.library} in \code{CompleteRange} certifying gapless coverage of \([0, 31000]\).}
\label{tab:intervals}
\begin{tabular}{@{}r r r r r r r @{\qquad} r r r r r r r@{}}
\toprule
\# & \code{lo} & \code{hi} & \code{span} & \code{depth} & \code{short} & \code{long} &
\# & \code{lo} & \code{hi} & \code{span} & \code{depth} & \code{short} & \code{long}\\
\midrule
1  &     0 & 11329 & 136 & 50 & 94 & 198 & 10 & 19773 & 20480 & 115 & 41 & 77 & 181\\
2  & 11329 & 13741 & 131 & 48 & 89 & 193 & 11 & 20480 & 21258 & 113 & 40 & 75 & 179\\
3  & 13741 & 15208 & 127 & 46 & 87 & 191 & 12 & 21258 & 22170 & 111 & 39 & 74 & 178\\
4  & 15208 & 16233 & 125 & 45 & 85 & 189 & 13 & 22170 & 23262 & 108 & 38 & 72 & 176\\
5  & 16233 & 17072 & 123 & 44 & 83 & 187 & 14 & 23262 & 24654 & 104 & 37 & 69 & 173\\
6  & 17072 & 17789 & 121 & 43 & 82 & 186 & 15 & 24654 & 26494 & 100 & 35 & 66 & 170\\
7  & 17789 & 18464 & 120 & 43 & 80 & 184 & 16 & 26494 & 29094 &  92 & 33 & 61 & 165\\
8  & 18464 & 19107 & 118 & 42 & 79 & 183 & 17 & 29094 & 31000 &  88 & 31 & 53 & 157\\
9  & 19107 & 19773 & 117 & 42 & 78 & 182 &    &       &       &     &    &    &    \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Transition endpoints}\label{subsec:xy-endpoints}

Fix any spin \(S \ge 196\) and coupling \(J > 0\), and let \(E = \{\beta > 0 : \mu(S, J, \beta) > 0\}\). By Theorem~\ref{thm:mass}(3), \(E\) is open in \(\R\). By Theorem~\ref{thm:high-temp}, \((0, a_0] \subset E\) where \(a_0 = (32 J A^2)^{-1} > 0\); by Section~\ref{subsec:three-rays}, \([b_0, \infty) \subset E^c\) where \(b_0 = 13/J\). Set (\code{Endpoints}, \code{Transition})
\[
  u = \inf\bigl([a_0, \infty) \cap E^c\bigr),
  \qquad
  v = \sup E.
\]
Because \([a_0, \infty) \cap E^c\) is closed and nonempty (containing \(b_0\)) while \(a_0 \in E\), we have \(a_0 < u \le v \le b_0\) and \(u \notin E\). Every \(\beta \in (0, u)\) belongs to \(E\) (massive phase), while \(u\) and every \(\beta \ge v\) belong to \(E^c\) (algebraic phase, because \(E\) is open so \(v = \sup E \notin E\)). Finally, by definition of the supremum, for every \(s < v\) there exists \(\beta \in E\) with \(s < \beta < v\). Since \(S\) and \(J\) remain fixed throughout, this completes the proof of Theorem~\ref{thm:bkt-transition}.

\section{The Soft-Core Bose--Hubbard Model}\label{sec:bose}

We now turn to the soft-core Bose--Hubbard Hamiltonian~\eqref{eq:bose-H} with fixed hopping \(t = 1\), on-site repulsion \(\Uint = 2\), and chemical potential \(\muchem = 2\nu - 1\) (\(\nu \in \Nat\)), proving Theorems~\ref{thm:full-fock}--\ref{thm:bose-bkt}. Unlike finite-spin models, local occupation numbers are unbounded, so the full-Fock thermal traces and their twist derivatives must first be constructed uniformly in the local ceiling \(m + 1\) before studying spatial correlations and stiffness.

\subsection{Full-Fock thermal traces}\label{subsec:fock-sums}

Fix \(L = n + 4 \ge 4\), \(\nu \in \Nat\), and \(\beta > 0\). Comparing the hopping operator against the confining quadratic on-site potential \(\sum_x (n_x - \nu)^2\) yields a ceiling-independent thermal density scale (\code{DensityBound}, \code{Population})
\begin{equation}\label{eq:bose-scale}
  B(\nu, \beta) = 10^8 + \nu + \frac{1}{\sqrt{\beta}},
\end{equation}
such that \(16 B(\nu, \beta)\) bounds both the local mean occupation and the normalized nearest-neighbor hopping expectation uniformly over all local ceilings \(m \ge \nu - 1\) (and in particular yields finite volume-dependent trace ceilings on \(Z_{L,m}^{(\nu)}\) and \(N_{L,m}^{(\nu)}(x)\) independent of \(m\); \code{VolumeCap}).

Adding a diagonal shift to the truncated Hamiltonian turns every generator matrix entry nonnegative, producing a monotone positive letter expansion (\code{Alphabet}, \code{PageLaw}, \code{Growth}). Comparing two ceilings \(m_1 \le m_2\) under the same diagonal shift shows that \(Z_{L,m}^{(\nu)}\) and \(N_{L,m}^{(\nu)}(x)\) are monotone nondecreasing in \(m\) and uniformly bounded above, hence convergent as \(m \to \infty\) (\code{FullTrace}).

To identify these limits with the exact untruncated Fock space (\code{Sectors}--\code{FockTwist}):
\begin{enumerate}
  \item Every occupation map \(f : \Lambda_L \to \Nat\) has finite total particle number \(k = \sum_{x \in \Lambda_L} f(x)\) and therefore sits uniquely in the canonical sector \(\mathcal S_{L,k}\) (where every local occupation is at most \(k\)). On \(\mathcal S_{L,k}\), the truncated operators with ceiling \(m + 1 \ge k + 1\) preserve \(\mathcal S_{L,k}\) and agree identically with the exact bosonic matrix elements \(\sqrt{\sigma(x)}\sqrt{\tau(y)}\) (\code{NumberBlock}, \code{FockMove}, \code{BlockHeat}).
  \item Consequently, the \(k\)-particle contribution to \(Z_{L,m}^{(\nu)}\), \(N_{L,m}^{(\nu)}(x)\), and \(Z_{L,m,i}^{(\nu)}(\theta)\) stabilizes once \(m \ge k\). Monotone convergence for the nonnegative real traces establishes the first two sector sums in~\eqref{eq:fock-sums} (\code{RealSectors}).
  \item For the complex seam-twisted trace at arbitrary \(\theta \in \R\), a diamagnetic diagonal estimate bounds every sector term in modulus by the untwisted \(k\)-particle trace \(\Tr(\ee^{-\beta H_{L;k}^{(\nu)}})\), and each twisted sector trace is real and strictly positive. Dominated convergence yields the absolute convergence of the third identity in~\eqref{eq:fock-sums}, together with \(0 < Z_{L,i}^{(\nu)}(\theta) \le Z_L^{(\nu)}\) (\code{DominateAngle}, \code{FockTwist}). Retaining the \(m = 0\) contribution (local occupation ceiling \(1\)) provides \(G_L^{(\nu)}(x) > 0\) and \(U_{L,i}^{(\nu)} > 0\) at every finite volume (\code{BoseParticle}).
\end{enumerate}

Differentiating \(Z_{L,i}^{(\nu)}(\theta)\) with respect to \(\theta\) requires uniform control of increments in \(m\) for both the first and second \(\theta\)-derivatives. Because multiplying the hopping coefficient by \(4\) dominates the incremental weights weighted by \(1\), \(\abs{W_i}\), and \(W_i^2\) simultaneously (\code{FourMore}, \code{Dominate}), the telescoping series of first and second derivatives converge uniformly in \(\theta\) (\code{Increments}, \code{GrandResponse}). Therefore \(\theta \mapsto \log Z_{L,i}^{(\nu)}(\theta)\) is twice differentiable at \(\theta = 0\) with first derivative \(0\) and second derivative \(-U_{L,i}^{(\nu)}\), and the truncated curvatures converge to the full-Fock helicity modulus~\eqref{eq:bose-U-conv}. This proves Theorems~\ref{thm:full-fock} and~\ref{thm:bose-response}.

\subsection{Upper bounds}\label{subsec:bose-hot}

Whereas Stachura, Pusz, and Wojtkiewicz~\cite{spw2020} used the Bogoliubov inequality to control the order parameter obtained by removing a symmetry-breaking field after the thermodynamic limit, we bound the zero-field one-body density matrix pointwise. Because the general continuous-symmetry bound of~\cite{bfu2017} assumes bounded local operators while truncated bosonic creation norms diverge with the ceiling \(m\), the key step in our rotation estimate is uniformity in \(m\).

Writing \(G_{L,m}^{(\nu)}(x) = N_{L,m}^{(\nu)}(x) / Z_{L,m}^{(\nu)}\), positivity allows us to absorb the insertion \(\beta M_{0,x}^{(m)}\) into the tilted exponential; after symmetrization, the ceiling-uniform density bound for the perturbed generator yields (\code{Inserted}, \code{ArcCost}, \code{GaugeBose})
\begin{equation}\label{eq:bose-gauge}
  G_{L,m}^{(\nu)}(x)
  \le \beta^{-1} \exp\!\left[16\beta B\left(1 + \sum_{a \in \vec E_L} (\nabla_a f)^2\right) - \bigl(f(x) - f(0)\bigr)\right]
\end{equation}
for every \(m \ge \nu - 1\) and every real field \(f : \Lambda_L \to \R\) with \(\abs{\nabla_a f} \le 1\), where \(B = B(\nu, \beta)\) is~\eqref{eq:bose-scale}. Choosing the radial shell field of Section~\ref{subsec:power-upper} and sending \(m \to \infty\) yields the uniform all-temperature algebraic upper bound (\code{PowerBose}):
\begin{equation}\label{eq:bose-power-explicit}
  G_L^{(\nu)}(x) \le C(\nu, \beta)\bigl(1 + R(x)\bigr)^{-\eta(\nu, \beta)},
  \quad
  C(\nu, \beta) = \beta^{-1}\ee^{16\beta B},
  \quad
  \eta(\nu, \beta) = \frac{1}{64(1 + 16\beta B)}.
\end{equation}
Splitting the spatial average at box radius \(k\) just as in Section~\ref{subsec:power-upper} yields
\(L^{-2}\sum_{x\in\Lambda_L} G_L^{(\nu)}(x) \to 0\) as \(L \to \infty\), establishing Theorem~\ref{thm:bose-power}.

In the high-temperature Bose--Hubbard regime, exponential clustering was established for observables of finite boson norm by Ueltschi~\cite[Theorem~4.1]{ueltschi1999} and for local polynomial observables (including creation and annihilation operators), together with occupation-moment bounds, by Tong, Kuwahara, and Gong~\cite[Theorems~1 and~2]{tkg2026}; our path estimate~\eqref{eq:bose-hot} controls both the one-body density matrix and the global twist curvature at the same explicit temperatures.

At high temperature, the witness-path extraction of Section~\ref{subsec:high-temp} operates on the shifted positive Bose alphabet uniformly in \(m \ge \nu\) whenever \(16 \beta B(\nu, \beta) \le 1/32\) (\code{HighBose}). When \(0 < \beta \le a_1 := [1024(10^8 + \nu)]^{-1}\), we have \(\beta(10^8 + \nu) \le 2^{-10}\) and \(\sqrt{\beta} \le 2^{-10}\), whence \(16\beta B(\nu, \beta) = 16\beta(10^8 + \nu) + 16\sqrt{\beta} \le 1/32\) (\code{BoseRegions}). Sending \(m \to \infty\) gives~\eqref{eq:bose-hot} for all \(L \ge 4\), \(x \in \Lambda_L\), and \(i \in \{0, 1\}\), and hence \(U_{L,i}^{(\nu)} \to 0\), proving part~(2) of Theorem~\ref{thm:bose-bkt}.

\subsection{Low-temperature superfluid ray}\label{subsec:bose-cold}

Because an all-temperature dichotomy is not assumed for the Bose--Hubbard model, we establish both the uniform stiffness floor \(U_{L,i}^{(\nu)} \ge 3/10\) and the pointwise algebraic lower bound \(G_L^{(\nu)}(x) \ge (\nu/9)(1+R(x))^{-1/2048}\) directly on \emph{every} period \(L \ge 4\) (even and odd) throughout \(\beta \ge 1\).

Fix an integer center \(\nu \ge 2^{15456}\), \(\beta \ge 1\), and any finite ceiling \(m \ge 2\nu\). We slice out a short imaginary-time slab of duration \(\tau = t_0 / \nu\) from \(\beta = \tau + (\beta - \tau)\), where the clock parameters are chosen independently of \(\beta\), \(m\), and \(L\) (\code{BoseClocks}):
\begin{equation}\label{eq:bose-clocks}
  t_0 = 2^{1087}, \qquad
  K = 2^{1125}, \qquad
  \xi = 2^{-2173}, \qquad
  \epsilon = 2^{-4423}, \qquad
  T = 2^{4436},
\end{equation}
with auxiliary parameters \(r = 32(T + 1)\) and \(f = \xi / (64 + 16 t_0 r)\) (\code{Filling}). The four stability inequalities required to control local occupation fluctuations along the slab, integrated well-potential variations (\code{WellTube}), hop-count and residence-time tails (\code{SlabTails}), and exterior trace pressure (\code{ThermalBoost}, \code{Reservoir}) are
\begin{equation}\label{eq:bose-stable}
  10^{10} \le \nu, \qquad
  t_0 \le \nu, \qquad
  32 r \le f \nu, \qquad
  8 K \le t_0 f^2 \nu.
\end{equation}
Because \(f\) is very small, the last two inequalities force a large sufficient center; pure power-of-two arithmetic verifies all four conditions simultaneously for every \(\nu \ge 2^{15456}\) (\code{BoseCenter}), without ever forming matrices of dimension \(\nu\).

Inside the slab, the softness parameter is \(\varepsilon = 2^{-520}/10^6\) (\code{Soft}) and the shift reward function is \(w(b) = 2\ee^{-\varepsilon(2b + 8)}\) (\code{TargetShift}). For both observables we pair an explicit integer reference current \(P\) on an arbitrary torus \(L \ge 4\) with a real height correction \(h\) whose curl-shifted trial current \(P + \mathrm{rot}\,h\) has controlled quadratic energy, repairing around sparse defect disks (\code{Dual}--\code{PositiveGain}):
\begin{itemize}
  \item \emph{Point-source current for \(G_L^{(\nu)}(x)\) (\code{SourcePath}, \code{ColdGreen}).} An explicit integer reference current \(P\) of divergence \(\delta_0 - \delta_x\) is paired with a real height correction \(h\) whose shifted trial current \(P + \mathrm{rot}\,h\) has squared energy at most \(B_x/8\), where \(B_x = 192[1 + \log(1 + R(x))]\). The resulting shift reward is \(w(B_x) = w(192)(1+R(x))^{-384\varepsilon}\); removing the discrete time grid (\code{GridAccess}) yields, for every \(m \ge 2\nu\) and \(\beta \ge 1\),
  \[
    \frac{N_{L,m}^{(\nu)}(x)}{Z_{L,m}^{(\nu)}}
    \ge \frac{\nu\, w(192)}{16}\bigl(1 + R(x)\bigr)^{-384\varepsilon}.
  \]
  \item \emph{Unit-winding current for \(U_{L,i}^{(\nu)}\) (\code{UnitFlux}, \code{ColdStiff}).} An explicit divergence-free integer reference loop \(P\) of unit net winding along axis \(i\) is paired with a real height correction \(h\) so that the shifted trial current \(P + \mathrm{rot}\,h\) is uniform of amplitude \(1/L\) along axis \(i\) and has squared energy \(1\) (fitting the trial budget \(b = 8\) in \code{around}). Shifting with both signs ensures that the sum of the slab winding and arbitrary integer exterior winding is nonzero on at least one branch (\code{SlabTurns}, \code{JoinedSlab}). Removing the time grid yields, for every \(m \ge 2\nu\), \(\beta \ge 1\), and \(i \in \{0, 1\}\),
  \[
    \frac{-\left.\partial_\theta^2 Z_{L,m,i}^{(\nu)}(\theta)\right|_{\theta=0}}{Z_{L,m}^{(\nu)}}
    \ge \frac{w(8)}{6}.
  \]
\end{itemize}
Passing to the full-Fock limit \(m \to \infty\) via Theorems~\ref{thm:full-fock} and~\ref{thm:bose-response}, and noting that \(w(192) \ge 9/5\), \(w(8) \ge 9/5\), and \(384\varepsilon \le 1/2048\) (\code{BoseRegions}), we obtain
\[
  G_L^{(\nu)}(x) \ge \frac{\nu}{9}\bigl(1 + R(x)\bigr)^{-1/2048},
  \qquad
  U_{L,i}^{(\nu)} \ge \frac{3}{10}
\]
for every \(L \ge 4\), \(x \in \Lambda_L\), \(i \in \{0, 1\}\), and \(\beta \ge 1\), proving part~(3)(a) of Theorem~\ref{thm:bose-bkt}.

Finally, the short-range and algebraic regimes are immediately disjoint because \(U_{L,i}^{(\nu)} \to 0\) cannot coexist with \(U_{L,i}^{(\nu)} \ge d > 0\) for all \(L \ge 4\) (\code{BoseTransition}). Setting
\[
  u = \inf\bigl\{\beta > 0 : \neg\,\mathrm{shortRange}(\nu, \beta)\bigr\},
  \qquad
  v = \sup\bigl\{\beta > 0 : \neg\,\mathrm{algebraicRange}(\nu, \beta)\bigr\},
\]
disjointness together with the explicit hot interval \((0, a_1]\) and cold half-line \([1, \infty)\) yields \(0 < a_1 \le u \le v \le 1\) with all properties in part~(3)(b) of Theorem~\ref{thm:bose-bkt}. No all-temperature dichotomy or temperature monotonicity is required for this endpoint construction.

\section{Discussion}\label{sec:discussion}

We conclude by placing the certified phase structure in the context of classical BKT theory, quantum lattice simulations, experimental observables, and the main remaining open problems.

\begin{enumerate}
  \item \emph{Why an all-spin dichotomy transforms the quantum BKT problem.}
  In classical planar spin systems, the Fr\"ohlich--Spencer Coulomb-gas expansion~\cite{fs1981} and the van Engelenburg--Lis loop-and-height proof~\cite{vel2023} establish power-law lower bounds and the sharp infinite-volume dichotomy directly. For the quantum XY model, Theorems~\ref{thm:mass} and~\ref{thm:dichotomy} separate the structural characterization of the two phases from the quantitative existence of the low-temperature phase and add a finite-volume criterion. Because the two-replica trace identity (Lemma~\ref{lem:sym-diff}), double-cover doubling, and finite-box shell Ward propagation hold for \emph{every} spin \(S \ge 1/2\), no third intermediate phase can occur at any fixed positive temperature: a single even torus with \(D_{L,i} < \alpha\) certifies the massive phase, whereas the reverse inequality on finitely many squares does not yet prove the algebraic phase. Conversely, establishing any uniform positive lower bound \(U_{L,i} \ge \delta > 0\) along an unbounded sequence of periods in a single direction rules out \(\mu > 0\) and automatically upgrades the state to the complete algebraic BKT phase on all odd and even periods, with \(U_{L,i} > 2/25\), \(U_{2k,i} \ge \alpha \approx 0.179\), two-sided power-law correlation bounds, and \(O_L \to 0\). This sharp one-sided criterion clarifies how finite-size stiffness data for \(S = 1/2\)~\cite{harada1998,melko2004,ceccarelli2013} relate to the asymptotic phase structure: proving a cofinal stiffness floor on a low-temperature ray \([\beta_0, \infty)\) would immediately yield the full fixed-spin BKT transition for \(S = 1/2\) without assuming monotonicity.

  \item \emph{Fixed quantum Hamiltonians and full-Fock bosonic control.}
  The short-time slab construction in Sections~\ref{sec:low-spin} and~\ref{sec:bose} works directly with the exact quantum thermal trace at fixed finite interactions and fixed finite \(\beta\), without taking a classical spin limit: conditioning on the arbitrary exterior imaginary-time winding \(W_{\mathrm{ext}}\) and shifting the slab current by an integer loop controls the winding fluctuations while retaining the exact occupation-dependent hopping amplitudes of both models. For soft-core bosons, removing the local occupation ceiling is physically essential: a finite occupation cutoff reduces the Bose--Hubbard model to a bounded-spin system, and while earlier simulations probed the stiffness across the finite-temperature transition of a quantum rotor model~\cite{cha2007}, ultracold bosonic gases in optical lattices~\cite{fwgf1989,jaksch1998,capogrosso2008} occupy the untruncated Fock space. Theorems~\ref{thm:full-fock} and~\ref{thm:bose-response} ensure that the grand-canonical sector sums and equilibrium twist curvature converge without truncation, and for every fixed \(\nu \ge 2^{15456}\), Theorem~\ref{thm:bose-bkt} establishes a uniform positive dimensionless stiffness (\(U_{L,i}^{(\nu)} \ge 3/10\)) together with vanishing condensate density (\(O_L \to 0\)) throughout \(\beta \ge 1\).

  \item \emph{Physical observables and experimental context.}
  Both diagnostics proved here correspond closely to measurable signatures of two-dimensional superfluidity and planar magnetism. In thin superfluid \({}^4\mathrm{He}\) films~\cite{bishop1978}, torsional-oscillator experiments probe the dynamical superfluid response, while the corresponding equilibrium twist curvature \(U_L = \beta\Upsilon_L\) is linked to winding fluctuations by the Pollock--Ceperley formula~\cite{pollock1987}. In trapped two-dimensional atomic gases~\cite{hadzibabic2006}, matter-wave interferometry probes the decay of the mean-square interference contrast with integration length as a signature of algebraic one-body coherence, while optical lattices realize the Bose--Hubbard Hamiltonian directly~\cite{jaksch1998}. Because our sufficient well-center threshold \(\nu \ge 2^{15456}\) is far above experimental fillings, our theorems establish the qualitative existence of the transition in the untruncated Hamiltonian rather than quantitative transition temperatures at realistic densities.

  \item \emph{Open problems.}
  Several major questions remain open beyond the scope of the present proofs:
  \begin{itemize}
    \item \emph{Small spins (especially \(S = 1/2\) and \(S = 1\)).} Monte Carlo studies of the \(S = 1/2\) quantum XY model~\cite{harada1997,harada1998} and semiclassical transition-temperature estimates across spin values in easy-plane quantum magnets~\cite[Fig.~8]{cuccoli2001} motivate lowering the sufficient spin bound below \(S = 196\) down to \(S = 1/2\)~\cite{spencer2015,frohlich2024}. By Theorem~\ref{thm:dichotomy}, the sole missing ingredient is a uniform positive stiffness floor along an unbounded sequence of periods at each fixed \(0 < T \le T_0\) for some \(T_0 > 0\).
    \item \emph{Uniqueness of the transition and critical behavior.} The fixed-temperature dichotomy does not exclude re-entry as \(\beta\) varies. While for the classical planar XY model a single critical point is known~\cite{vel2023} and a recent preprint reports the critical correlation exponent \(1/4\)~\cite{xyexponent2026}, proving uniqueness of the transition point (\(u = v\)), the universal stiffness jump~\cite{nk1977} (with its square-torus winding-sector correction~\cite{ps2000,hasenbusch2005}), and the exact critical exponent \(\eta(\beta_{\mathrm{BKT}}) = 1/4\)~\cite{kosterlitz1974} remains open for these quantum lattice models.
    \item \emph{Bose--Hubbard dichotomy and moderate filling.} Extending the fixed-temperature dichotomy (analogous to Theorem~\ref{thm:dichotomy}) to soft-core bosons, lowering the sufficient well center \(\nu\) from \(2^{15456}\) toward small integer values, and varying \(\Uint/t\) remain natural directions for future work. Even reaching \(\nu = 1\) at fixed chemical potential would still leave open the separate question of establishing a transition at fixed unit mean density, as explored numerically in~\cite{capogrosso2008}.
  \end{itemize}
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All eleven public theorems underlying Proposition~\ref{prop:xy-basics} and Theorems~\ref{thm:mass}--\ref{thm:bose-bkt} have been formalized and mechanically verified from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the accompanying standalone Lake package \code{quantum-bkt-lean} (distributed under the Apache-2.0 license, publicly available at \url{https://github.com/takkyu2/quantum-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25569339}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external solver enters the verification. Every finite rational certificate (including the \(17\) interval tables in Table~\ref{tab:intervals} and the \(60\)-term discrete Gaussian mixture bounds) is stored inside standard Lean source modules and verified directly by the Lean kernel.

\subsection{Declaration concordance}\label{subsec:concordance}

The independent specification file \code{Challenge.lean} (300 physical lines, 15,246 bytes) imports only \code{Mathlib}, states all model definitions and predicates in the \code{QXY} namespace (with \code{QXY.Bose} for the Bose--Hubbard observables), and places one intentional \code{by sorry} slot at each of the eleven public comparison targets listed in \code{comparator.json}. The entry point \code{Solution.lean} (122 lines) imports no part of \code{Challenge.lean}; it builds from an independent copy of the model definitions in \code{QXY/Model.lean} and proves all eleven targets across 893 modules under \code{QXY/}. Across the standalone repository there are 897 regular Lean source files (every file beginning with a \code{module} header), totaling 79,245 physical lines and 5,810,127 bytes (with the longest file, \code{QXY/DegreeGrid1.lean}, at 473 lines), within a 918-file standalone checkout totaling 6,156,475 bytes (5.87~MiB, excluding \code{.git} and \code{.lake}).

Table~\ref{tab:concordance} matches the eleven comparison targets in \code{Challenge.lean} and \code{Solution.lean} with the statements in this paper.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the eleven verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{QXY}) and the statements in this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Manuscript statement & Lean target (\code{QXY.*}) & Primary implementation modules\\
\midrule
Proposition~\ref{prop:xy-basics}(1) & \code{model_faithfulness} & \code{Model}, \code{Geometry}, \code{Ladder}, \code{Casimir}, \code{Statements}\\
Proposition~\ref{prop:xy-basics}(2) & \code{thermal_response} & \code{Twist}, \code{Words}, \code{Fourier}, \code{Moments}, \code{AngleLaw}, \code{Variance}, \code{Particle}\\
Theorem~\ref{thm:mass} & \code{mass_criterion} & \code{Threshold}, \code{RowFloor}, \code{Mass}, \code{Open}, \code{Rate}, \code{Massive}\\
Theorem~\ref{thm:dichotomy} & \code{all_spin_dichotomy} & \code{SymDifference}, \code{CoverBounds}, \code{RatioProduct}, \code{Stiffness}, \code{Doubling}, \code{FourPoint}, \code{ShellWard}, \code{Axis}, \code{Massless}\\
Theorem~\ref{thm:power-law} & \code{power_law} & \code{ProductLimit}, \code{SymmetricPart}, \code{Gauge}, \code{Radial}, \code{Power}\\
Theorem~\ref{thm:high-temp} & \code{high_temperature} & \code{Trail}, \code{WindTrail}, \code{Codes}, \code{Witness}, \code{High}\\
Theorem~\ref{thm:bkt-transition} & \code{bkt_transition} & \code{Low}, \code{MarkedRay}, \code{Settle}, \code{ThresholdMeter}, \code{CompleteRange}, \code{FilmWin}, \code{SparseCost}, \code{FrameLimit}, \code{Spin196}, \code{Endpoints}, \code{Transition}\\
Theorem~\ref{thm:full-fock} & \code{full_fock} & \code{DensityBound}, \code{VolumeCap}, \code{FullTrace}, \code{Sectors}, \code{NumberBlock}, \code{RealSectors}, \code{FockTwist}, \code{BoseParticle}\\
Theorem~\ref{thm:bose-response} & \code{bose_response} & \code{FourMore}, \code{Dominate}, \code{Increments}, \code{GrandResponse}, \code{FockResponse}\\
Theorem~\ref{thm:bose-power} & \code{bose_power_law} & \code{GaugeBose}, \code{PowerBose}\\
Theorem~\ref{thm:bose-bkt} & \code{bose_bkt} & \code{HighBose}, \code{SourcePath}, \code{UnitFlux}, \code{BoseClocks}, \code{BoseCenter}, \code{ColdGreen}, \code{ColdStiff}, \code{BoseRegions}, \code{BoseTransition}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification record}\label{subsec:verif-record}

As recorded in \code{docs/Verification.md} of the accompanying package (dated December 23, 2026 UTC), local mechanical verification was carried out on Apple Silicon macOS~27.2.1 (arm64, 10 logical CPUs, 24~GiB RAM, single-threaded Lean workers, \code{VERIFY_JOBS=2}) in two sequential stages:
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and axiom audit (\code{scripts/verify.sh}):} validated package metadata, pinned checkouts of all nine dependencies, \code{module} headers, file-size and line-count limits, prohibited tokens, and import acyclicity (\code{scripts/check.py}); compiled 895 modules into an empty build directory (2,133.57~s wall time, exit~0, peak single-process RSS 2,995,224,576 bytes); audited all 14,286 local kernel declaration entries (14,212 distinct names) in \code{Solution} and all 100 non-slot declarations in \code{Challenge} across independent Lake environments (\code{scripts/Interface.lean}); and verified \code{Axioms.lean}. Every public target depends exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}, with zero \code{sorry} in any solution module (the only 11 warnings are the deliberate target placeholders in \code{Challenge.lean}).
  \item \emph{Dual-kernel comparator replay (\code{scripts/compare.sh}):} exported \code{Challenge} (76,539,277 bytes) and \code{Solution} (629,093,209 bytes) and invoked \code{lake comparator} with a temporary configuration enabling \code{con-ron --jobs=2 --verified} (the committed \code{comparator.json} specifies no \code{external_kernels}) followed by Lean's default kernel (2,975.45~s total wall time, exit~0, peak single-process RSS 4,345,921,536 bytes). The external kernel \code{con-ron} accepted all 68,608 exported declarations in approximately 262.57~s, and Lean's default kernel accepted the solution in approximately 310.78~s.
\end{enumerate}
For the published standalone repository, the SHA-256 digests of the 897 regular Lean source files and of the 908 verification inputs (897 Lean files plus 11 workflow, citation, license, configuration, and script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{b5d5075d45034a1ef21360e0e9d47bea808566598ac5e505bf867162ec5cdb0d}},\\
  \text{\small\code{fde62ba04f015d0f1b29be97a0d0f136265d71ff35426cd560b3032a95d56201}}.
\end{gathered}
\]
The timed logs above were recorded on the pre-packaging source snapshot (\code{lean-sha256} \code{98c5e8f50101a866a2a2933a1b8e93a3f6d1e5c93ec6b3f4f6acdaaf0688380e}); subsequent standalone packaging edited only five one-line module-header comments (leaving all executable Lean code and proof terms byte-for-byte identical) and added release metadata, after which the five comment-edited modules, \code{Axioms.lean}, an eleven-theorem independent restatement (\code{Restated.lean}), \code{scripts/Interface.lean}, \code{scripts/check.py --manifest}, and the \code{PalomarSubmission} static validation suite all passed on the published tree.
The seventeen largest certificate tables (\code{QXY/DegreeGrid1.lean}--\code{DegreeGrid17.lean}) are arranged in four staggered import chains to keep concurrent memory use modest (observed process-tree peak RSS 4.75~GiB during \code{verify.sh} and 4.02~GiB during \code{compare.sh}).

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessment on macOS rather than hosted Linux registry execution or independent peer review. As with any human-readable manuscript accompanying a formalization, the English mathematical exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.


\begin{thebibliography}{99}
\raggedright
\linespread{1.02}\small
\setlength{\itemsep}{0.15\baselineskip}
\interlinepenalty=10000

\bibitem{mermin1966}
N. D. Mermin and H. Wagner,
\emph{Absence of ferromagnetism or antiferromagnetism in one- or two-dimensional isotropic Heisenberg models}.
Physical Review Letters \textbf{17}, 1133--1136 (1966).
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{doi:10.1103/PhysRevLett.17.1133}.

\bibitem{hohenberg1967}
P. C. Hohenberg,
\emph{Existence of long-range order in one and two dimensions}.
Physical Review \textbf{158}, 383--386 (1967).
\href{https://doi.org/10.1103/PhysRev.158.383}{doi:10.1103/PhysRev.158.383}.

\bibitem{fp1981}
J. Fr\"ohlich and C. Pfister,
\emph{On the absence of spontaneous symmetry breaking and of crystalline ordering in two-dimensional systems}.
Communications in Mathematical Physics \textbf{81}, 277--298 (1981).
\href{https://doi.org/10.1007/BF01208901}{doi:10.1007/BF01208901}.

\bibitem{mcbryan1977}
O. A. McBryan and T. Spencer,
\emph{On the decay of correlations in \(SO(n)\)-symmetric ferromagnets}.
Communications in Mathematical Physics \textbf{53}, 299--302 (1977).
\href{https://doi.org/10.1007/BF01609854}{doi:10.1007/BF01609854}.

\bibitem{fu2015}
J. Fr\"ohlich and D. Ueltschi,
\emph{Some properties of correlations of quantum lattice systems in thermal equilibrium}.
Journal of Mathematical Physics \textbf{56}, 053302 (2015).
\href{https://doi.org/10.1063/1.4921305}{doi:10.1063/1.4921305}.

\bibitem{bfu2017}
C. Benassi, J. Fr\"ohlich and D. Ueltschi,
\emph{Decay of correlations in 2D quantum systems with continuous symmetry}.
Annales Henri Poincar\'e \textbf{18}, 2831--2847 (2017).
\href{https://doi.org/10.1007/s00023-017-0571-4}{doi:10.1007/s00023-017-0571-4}.

\bibitem{berezinskii1971}
V. L. Berezinskii,
\emph{Destruction of long-range order in one-dimensional and two-dimensional systems having a continuous symmetry group I. Classical systems}.
Soviet Physics JETP \textbf{32}, 493--500 (1971)
[Zh. Eksp. Teor. Fiz. \textbf{59}, 907--920 (1970)].
\href{https://jetp.ras.ru/cgi-bin/dn/e_032_03_0493.pdf}{JETP PDF}.

\bibitem{berezinskii1972}
V. L. Berezinskii,
\emph{Destruction of long-range order in one-dimensional and two-dimensional systems possessing a continuous symmetry group II. Quantum systems}.
Soviet Physics JETP \textbf{34}, 610--616 (1972)
[Zh. Eksp. Teor. Fiz. \textbf{61}, 1144--1156 (1971)].
\href{https://www.jetp.ras.ru/cgi-bin/dn/e_034_03_0610.pdf}{JETP PDF}.

\bibitem{kt1972}
J. M. Kosterlitz and D. J. Thouless,
\emph{Long range order and metastability in two dimensional solids and superfluids. (Application of dislocation theory)}.
Journal of Physics C: Solid State Physics \textbf{5}, L124--L126 (1972).
\href{https://doi.org/10.1088/0022-3719/5/11/002}{doi:10.1088/0022-3719/5/11/002}.

\bibitem{kt1973}
J. M. Kosterlitz and D. J. Thouless,
\emph{Ordering, metastability and phase transitions in two-dimensional systems}.
Journal of Physics C: Solid State Physics \textbf{6}, 1181--1203 (1973).
\href{https://doi.org/10.1088/0022-3719/6/7/010}{doi:10.1088/0022-3719/6/7/010}.

\bibitem{fbj1973}
M. E. Fisher, M. N. Barber and D. Jasnow,
\emph{Helicity modulus, superfluidity, and scaling in isotropic systems}.
Physical Review A \textbf{8}, 1111--1124 (1973).
\href{https://doi.org/10.1103/PhysRevA.8.1111}{doi:10.1103/PhysRevA.8.1111}.

\bibitem{kosterlitz1974}
J. M. Kosterlitz,
\emph{The critical properties of the two-dimensional xy model}.
Journal of Physics C: Solid State Physics \textbf{7}, 1046--1060 (1974).
\href{https://doi.org/10.1088/0022-3719/7/6/005}{doi:10.1088/0022-3719/7/6/005}.

\bibitem{nk1977}
D. R. Nelson and J. M. Kosterlitz,
\emph{Universal jump in the superfluid density of two-dimensional superfluids}.
Physical Review Letters \textbf{39}, 1201--1205 (1977).
\href{https://doi.org/10.1103/PhysRevLett.39.1201}{doi:10.1103/PhysRevLett.39.1201}.

\bibitem{bishop1978}
D. J. Bishop and J. D. Reppy,
\emph{Study of the superfluid transition in two-dimensional \({}^4\mathrm{He}\) films}.
Physical Review Letters \textbf{40}, 1727--1730 (1978).
\href{https://doi.org/10.1103/PhysRevLett.40.1727}{doi:10.1103/PhysRevLett.40.1727}.

\bibitem{hadzibabic2006}
Z. Hadzibabic, P. Kr\"uger, M. Cheneau, B. Battelier and J. Dalibard,
\emph{Berezinskii--Kosterlitz--Thouless crossover in a trapped atomic gas}.
Nature \textbf{441}, 1118--1121 (2006).
\href{https://doi.org/10.1038/nature04851}{doi:10.1038/nature04851}.

\bibitem{fs1981}
J. Fr\"ohlich and T. Spencer,
\emph{The Kosterlitz--Thouless transition in two-dimensional Abelian spin systems and the Coulomb gas}.
Communications in Mathematical Physics \textbf{81}, 527--602 (1981).
\href{https://doi.org/10.1007/BF01208273}{doi:10.1007/BF01208273}.

\bibitem{vel2023}
D. van Engelenburg and M. Lis,
\emph{An elementary proof of phase transition in the planar XY model}.
Communications in Mathematical Physics \textbf{399}, 85--104 (2023).
\href{https://doi.org/10.1007/s00220-022-04550-3}{doi:10.1007/s00220-022-04550-3}.

\bibitem{lammers2023}
P. Lammers,
\emph{Bijecting the BKT transition}.
Preprint (2023, revised 2026).
\href{https://arxiv.org/abs/2301.06905}{arXiv:2301.06905}.

\bibitem{spencer2015}
T. Spencer,
\emph{Results and conjectures about the XY model}.
Lecture slides (June 9, 2015),
\href{https://agenda.infn.it/event/9369/contributions/79387/attachments/57555/67885/Spencer.pdf}{``More Problems and Conjectures''}.

\bibitem{frohlich2024}
J. Fr\"ohlich,
\emph{Phase transitions, spontaneous symmetry breaking, and Goldstone's theorem}.
In \emph{Encyclopedia of Condensed Matter Physics}, 2nd ed., Elsevier, 158--173 (2024).
\href{https://doi.org/10.1016/B978-0-323-90800-9.00275-4}{doi:10.1016/B978-0-323-90800-9.00275-4}.

\bibitem{spw2020}
P. Stachura, W. Pusz and J. Wojtkiewicz,
\emph{Non-existence of Bose--Einstein condensation in Bose--Hubbard model in dimensions 1 and 2}.
Journal of Mathematical Physics \textbf{61}, 113303 (2020).
\href{https://doi.org/10.1063/5.0009128}{doi:10.1063/5.0009128}.

\bibitem{dls1978}
F. J. Dyson, E. H. Lieb and B. Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{kls1988}
T. Kennedy, E. H. Lieb and B. S. Shastry,
\emph{The XY model has long-range order for all spins and all dimensions greater than one}.
Physical Review Letters \textbf{61}, 2582--2584 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2582}{doi:10.1103/PhysRevLett.61.2582}.

\bibitem{fwgf1989}
M. P. A. Fisher, P. B. Weichman, G. Grinstein and D. S. Fisher,
\emph{Boson localization and the superfluid-insulator transition}.
Physical Review B \textbf{40}, 546--570 (1989).
\href{https://doi.org/10.1103/PhysRevB.40.546}{doi:10.1103/PhysRevB.40.546}.

\bibitem{loh1985}
E. Loh, Jr., D. J. Scalapino and P. M. Grant,
\emph{Monte Carlo studies of the quantum XY model in two dimensions}.
Physical Review B \textbf{31}, 4712--4714 (1985).
\href{https://doi.org/10.1103/PhysRevB.31.4712}{doi:10.1103/PhysRevB.31.4712}.

\bibitem{ding1990}
H.-Q. Ding and M. S. Makivi\'c,
\emph{Kosterlitz--Thouless transition in the two-dimensional quantum XY model}.
Physical Review B \textbf{42}, 6827--6830 (1990).
\href{https://doi.org/10.1103/PhysRevB.42.6827}{doi:10.1103/PhysRevB.42.6827}.

\bibitem{sznajd1992}
J. Sznajd,
\emph{Comment on ``Kosterlitz--Thouless transition in the two-dimensional quantum XY model''}.
Physical Review B \textbf{45}, 489--490 (1992).
\href{https://doi.org/10.1103/PhysRevB.45.489}{doi:10.1103/PhysRevB.45.489}.

\bibitem{dingreply1992}
H. Q. Ding and M. S. Makivi\'c,
\emph{Reply to ``Comment on `Kosterlitz--Thouless transition in the two-dimensional quantum XY model'\,''}.
Physical Review B \textbf{45}, 491--492 (1992).
\href{https://doi.org/10.1103/PhysRevB.45.491}{doi:10.1103/PhysRevB.45.491}.

\bibitem{pollock1987}
E. L. Pollock and D. M. Ceperley,
\emph{Path-integral computation of superfluid densities}.
Physical Review B \textbf{36}, 8343--8352 (1987).
\href{https://doi.org/10.1103/PhysRevB.36.8343}{doi:10.1103/PhysRevB.36.8343}.

\bibitem{harada1997}
K. Harada and N. Kawashima,
\emph{Universal jump in the helicity modulus of the two-dimensional quantum XY model}.
Physical Review B \textbf{55}, R11949--R11952 (1997).
\href{https://doi.org/10.1103/PhysRevB.55.R11949}{doi:10.1103/PhysRevB.55.R11949}.

\bibitem{harada1998}
K. Harada and N. Kawashima,
\emph{Kosterlitz--Thouless transition of quantum XY model in two dimensions}.
Journal of the Physical Society of Japan \textbf{67}, 2768--2776 (1998).
\href{https://doi.org/10.1143/JPSJ.67.2768}{doi:10.1143/JPSJ.67.2768}.

\bibitem{ceccarelli2013}
G. Ceccarelli, J. Nespolo, A. Pelissetto and E. Vicari,
\emph{Universal behavior of two-dimensional bosonic gases at Berezinskii--Kosterlitz--Thouless transitions}.
Physical Review B \textbf{88}, 024517 (2013).
\href{https://doi.org/10.1103/PhysRevB.88.024517}{doi:10.1103/PhysRevB.88.024517}.

\bibitem{capogrosso2008}
B. Capogrosso-Sansone, \c{S}. G. S\"oyler, N. Prokof'ev and B. Svistunov,
\emph{Monte Carlo study of the two-dimensional Bose--Hubbard model}.
Physical Review A \textbf{77}, 015602 (2008).
\href{https://doi.org/10.1103/PhysRevA.77.015602}{doi:10.1103/PhysRevA.77.015602}.

\bibitem{lean4}
L. de Moura and S. Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science \textbf{12699}, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs}, ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{ps2000}
N. V. Prokof'ev and B. V. Svistunov,
\emph{Two definitions of superfluid density}.
Physical Review B \textbf{61}, 11282--11284 (2000).
\href{https://doi.org/10.1103/PhysRevB.61.11282}{doi:10.1103/PhysRevB.61.11282}.

\bibitem{melko2004}
R. G. Melko, A. W. Sandvik and D. J. Scalapino,
\emph{Aspect-ratio dependence of the spin stiffness of a two-dimensional XY model}.
Physical Review B \textbf{69}, 014509 (2004).
\href{https://doi.org/10.1103/PhysRevB.69.014509}{doi:10.1103/PhysRevB.69.014509}.

\bibitem{hasenbusch2005}
M. Hasenbusch,
\emph{The two dimensional XY model at the transition temperature: A high precision Monte Carlo study}.
Journal of Physics A: Mathematical and General \textbf{38}, 5869--5884 (2005).
\href{https://doi.org/10.1088/0305-4470/38/26/003}{doi:10.1088/0305-4470/38/26/003}.

\bibitem{durand2026}
T. Durand and P. Lammers,
\emph{The BKT transition and surface tension differentiability}.
Preprint (2026).
\href{https://arxiv.org/abs/2605.28473}{arXiv:2605.28473}.

\bibitem{ito1982}
K. R. Ito,
\emph{Clustering in low-dimensional \(SO(N)\)-invariant statistical models with long-range interactions}.
Journal of Statistical Physics \textbf{29}, 747--760 (1982).
\href{https://doi.org/10.1007/BF01011788}{doi:10.1007/BF01011788}.

\bibitem{koma1992}
T. Koma and H. Tasaki,
\emph{Decay of superconducting and magnetic correlations in one- and two-dimensional Hubbard models}.
Physical Review Letters \textbf{68}, 3248--3251 (1992).
\href{https://doi.org/10.1103/PhysRevLett.68.3248}{doi:10.1103/PhysRevLett.68.3248}.

\bibitem{ginibre1970}
J. Ginibre,
\emph{General formulation of Griffiths' inequalities}.
Communications in Mathematical Physics \textbf{16}, 310--328 (1970).
\href{https://doi.org/10.1007/BF01646537}{doi:10.1007/BF01646537}.

\bibitem{gallavotti1971}
G. Gallavotti,
\emph{A proof of the Griffiths inequalities for the X-Y model}.
Studies in Applied Mathematics \textbf{50}, 89--92 (1971).
\href{https://doi.org/10.1002/sapm197150189}{doi:10.1002/sapm197150189}.

\bibitem{blu2016}
C. Benassi, B. Lees and D. Ueltschi,
\emph{Correlation inequalities for the quantum XY model}.
Journal of Statistical Physics \textbf{164}, 1157--1166 (2016).
\href{https://doi.org/10.1007/s10955-016-1580-2}{doi:10.1007/s10955-016-1580-2}.

\bibitem{blu2017}
C. Benassi, B. Lees and D. Ueltschi,
\emph{Correlation inequalities for classical and quantum XY models}.
In \emph{Advances in Quantum Mechanics}, Springer INdAM Series \textbf{18}, 15--31 (2017).
\href{https://doi.org/10.1007/978-3-319-58904-6_2}{doi:10.1007/978-3-319-58904-6\_2}.

\bibitem{kanazawa2009}
T. Kanazawa,
\emph{Generalizing the Tomboulis--Yaffe inequality to \(SU(N)\) lattice gauge theories and general classical spin systems}.
Annals of Physics \textbf{324}, 1634--1665 (2009).
\href{https://doi.org/10.1016/j.aop.2009.04.002}{doi:10.1016/j.aop.2009.04.002}.

\bibitem{ahps2021}
M. Aizenman, M. Harel, R. Peled and J. Shapiro,
\emph{Depinning in integer-restricted Gaussian fields and BKT phases of two-component spin models}.
Preprint (2021, revised 2022).
\href{https://arxiv.org/abs/2110.09498}{arXiv:2110.09498}.

\bibitem{kp2017}
V. Kharash and R. Peled,
\emph{The Fr\"ohlich--Spencer proof of the Berezinskii--Kosterlitz--Thouless transition}.
Preprint (2017).
\href{https://arxiv.org/abs/1711.04720}{arXiv:1711.04720}.

\bibitem{ueltschi1999}
D. Ueltschi,
\emph{Analyticity in Hubbard models}.
Journal of Statistical Physics \textbf{95}, 693--717 (1999).
\href{https://doi.org/10.1023/A:1004599410952}{doi:10.1023/A:1004599410952}.

\bibitem{tkg2026}
X.-H. Tong, T. Kuwahara and Z. Gong,
\emph{Clustering theorem for Bose--Hubbard class Gibbs states}.
Communications in Mathematical Physics \textbf{407}, 245 (2026).
\href{https://doi.org/10.1007/s00220-026-05730-1}{doi:10.1007/s00220-026-05730-1}.

\bibitem{cha2007}
M.-C. Cha and J.-W. Lee,
\emph{Finite-temperature phase transitions in a two-dimensional boson Hubbard model}.
Physical Review Letters \textbf{98}, 266406 (2007).
\href{https://doi.org/10.1103/PhysRevLett.98.266406}{doi:10.1103/PhysRevLett.98.266406}.

\bibitem{jaksch1998}
D. Jaksch, C. Bruder, J. I. Cirac, C. W. Gardiner and P. Zoller,
\emph{Cold bosonic atoms in optical lattices}.
Physical Review Letters \textbf{81}, 3108--3111 (1998).
\href{https://doi.org/10.1103/PhysRevLett.81.3108}{doi:10.1103/PhysRevLett.81.3108}.

\bibitem{cuccoli2001}
A. Cuccoli, T. Roscilde, V. Tognetti, R. Vaia and P. Verrucchi,
\emph{Phase transitions in two-dimensional anisotropic quantum magnets}.
The European Physical Journal B \textbf{20}, 55--64 (2001).
\href{https://doi.org/10.1007/BF01313912}{doi:10.1007/BF01313912}.

\bibitem{xyexponent2026}
OpenAI,
\emph{The critical correlation exponent of the planar XY model}.
\href{https://github.com/openai/math/tree/main/preprints/The-critical-correlation-exponent-of-the-planar-XY-model-September-24-2026}{Preprint (September 24, 2026)}.

\end{thebibliography}
\end{document}